\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,enumerate}
\usepackage[margin=29mm,headheight=14pt]{geometry}
\usepackage{microtype}
\usepackage{mathtools}
\usepackage{xcolor}
\usepackage{booktabs,tabularx}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{1C3546}
\definecolor{sea}{HTML}{006E73}
\definecolor{ember}{HTML}{A6461E}
\definecolor{slate}{HTML}{536674}
\usepackage[unicode,hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Sharp growth and asymptotic Bieberbach bounds for univalent quaternionic functions},
  pdfauthor={Ren Hu, Pan Lian, Yunbo Tian},
  pdfsubject={Geometric function theory on the quaternionic unit ball},
  pdfkeywords={slice regular functions, univalence, growth theorem, Hayman regularity, Bieberbach problem}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\HH}{\mathbb H}
\newcommand{\BB}{\mathbb B}
\newcommand{\DD}{\mathbb D}
\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb R}
\newcommand{\SSph}{\mathbb S}
\newcommand{\cS}{\Sigma}
\newcommand{\cB}{\mathcal B}
\newcommand{\cL}{\mathcal L}
\newcommand{\cJ}{\mathcal J}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\mathrm d}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\qre}{\operatorname{Re}_{\HH}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\sh}{\mathcal S_{\HH}}
\newcommand{\bstar}[1]{\lVert#1\rVert_*}
\newcommand{\figcap}[1]{\small\caption{#1}}
\newcommand{\proofstep}[1]{%
  \par\addvspace{.45\baselineskip}\noindent
  \emph{#1.}\nobreak\enspace\ignorespaces}
\tikzset{
 diagram/.style={font=\small,line cap=round,line join=round,>=Stealth,
                 text=ink,draw=ink},
 axis/.style={draw=slate,line width=.55pt,-{Stealth[length=4.6pt]}},
 guide/.style={draw=slate,line width=.5pt,dash pattern=on 2.2pt off 2.2pt},
 maincurve/.style={draw=sea,line width=1.15pt},
 altcurve/.style={draw=ember,line width=1.05pt},
 dlabel/.style={font=\footnotesize\sffamily,text=slate}
}

\title[Sharp growth and asymptotic Bieberbach bounds]
  {Sharp growth and asymptotic Bieberbach bounds for univalent quaternionic functions}

\author[Ren Hu]{Ren Hu}
\address[Ren Hu]{School of Computing and Information Technology,
  Great Bay University, University Road No.~16, Dongguan 523000, China,
  and Tsinghua Shenzhen International Graduate School,
  Tsinghua University, Xili Road University Town of Shenzhen,
  Shenzhen 518055, China}
\email{\href{mailto:renhu@gbu.edu.cn}{renhu@gbu.edu.cn}}

\author[Pan Lian]{Pan Lian}
\address[Pan Lian]{School of Mathematical Sciences, Tianjin Normal University,
  Binshui Road No.~393, Tianjin 300387, China}
\email{\href{mailto:panlian@tjnu.edu.cn}{panlian@tjnu.edu.cn}}
\thanks{Pan Lian is the corresponding author.}

\author[Yunbo Tian]{Yunbo Tian}
\address[Yunbo Tian]{School of Mathematics and Statistics, Linyi University,
  Linyi 276000, China}
\email{\href{mailto:tianyunbobo@163.com}{tianyunbobo@163.com}}

\date{}

\begin{document}

\begin{abstract}
In this paper, we establish several fundamental theorems in quaternionic geometric function theory. For normalized univalent slice regular functions on the unit ball, we prove the sharp growth theorem, the Koebe quarter theorem and Hayman's regularity theorem. We obtain the Bieberbach and Zalcman inequalities for \(n=2\) and, for each fixed function, the Bieberbach bound for all sufficiently large \(n\). Our proofs depart from the classical planar arguments by comparing pairs of roots over complex targets and integrating preimage counts along real lines. We also provide a formal verification of the main results in Lean 4.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

The Koebe function \(K(z)=z/(1-z)^2\) is extremal for both growth and coefficients. If \(g(z)=z+\sum_{n\ge2}a_n z^n\) is univalent on the unit disk, its maximum modulus satisfies \(M_g(r)\le K(r)\) and its coefficients satisfy \(|a_n|\le n\) \cite{dB,Duren}. Hayman's regularity theorem \cite{Hayman} links the two estimates. For each fixed \(g\), the ratios \(M_g(r)/K(r)\) and \(|a_n|/n\) have the same limit as \(r\uparrow1\) and \(n\to\infty\), respectively.

Gentili and Struppa \cite{GS06,GS07} introduced slice regular functions by requiring holomorphy on each complex plane \(\CC_I=\RR+\RR I\), \(I^2=-1\), with left multiplication by \(I\) as the complex structure on \(\HH\). On the unit ball \(\BB=\{q\in\HH:|q|<1\}\), the representation formula of Colombo, Gentili and Sabadini \cite{CGS} recovers \(f(x+yI)\) for every \(I\) from \(f(x\pm yJ)\) on one slice \(\CC_J\) (see also \cite{CGSS}).

Let \(\sh\) consist of the normalized slice regular functions injective on all of \(\BB\). For \(f\in\sh\) and the Koebe functions \(K_u\), \(|u|=1\), we write the coefficients on the right,
\[
   f(q)=q+\sum_{n=2}^{\infty}q^n a_n,\qquad a_n\in\HH,
   \qquad
   K_u(q)=\sum_{n=1}^\infty n q^n u^{n-1}.
\]
The restriction of \(K_1\) to any slice is the planar Koebe function. For \(J\perp I\), projecting \(K_I\) onto \(\CC_J\) destroys \emph{injectivity} even on the real radius (Figure~\ref{fig:projection}).

\begingroup \setlength{\intextsep}{8pt plus 2pt minus 2pt}
\begin{figure}[!htb]
\centering
\begin{tikzpicture}[diagram,scale=.91]
  \begin{scope}[shift={(0,0)}]
    \draw[axis] (-.35,0)--(3.85,0) node[right] {\(\RR\)};
    \draw[axis] (0,-.20)--(0,3.91) node[above] {\(I\)};
    \draw[maincurve] (0,0) arc[start angle=-90,end angle=90,radius=1.70];
    \draw[guide] (1.47224,0)--(1.47224,2.55);
    \draw[slate,thin] (-.075,1.7)--(.075,1.7);
    \node[left] at (-.05,1.7) {\(\frac14\)};
    \node[left] at (0,3.4) {\(\frac12\)};
    \node[below left] at (0,0) {\(0\)};
    \draw[sea,fill=white,line width=.85pt] (0,3.40) circle (2.05pt);
    \fill[sea] (1.47224,.85) circle (2pt) node[right=4pt] {\(K_I(x_1)\)};
    \fill[sea] (1.47224,2.55) circle (2pt) node[right=4pt] {\(K_I(x_2)\)};
    \fill[ember] (1.47224,0) circle (2pt) node[below=3pt] {\(\sqrt3/8\)};
    \draw[sea,-{Stealth[length=5pt]},line width=.9pt] (0,0)
       arc[start angle=-90,end angle=-54,radius=1.70];
    \node[dlabel] at (1.65,-.90) {Image of the real radius};
  \end{scope}
  \begin{scope}[shift={(6.05,0)}]
    \draw[axis] (-.20,0)--(5.93,0) node[right] {\(x\)};
    \draw[axis] (0,-.17)--(0,3.91) node[above] {\(g_J(x)\)};
    \draw[guide] (0,2.85788)--(3.060,2.85788);
    \draw[guide] (1.42013,0)--(1.42013,2.85788);
    \draw[guide] (3.060,0)--(3.060,2.85788);
    \node[left] at (0,2.85788) {\(\sqrt3/8\)};
    \draw[altcurve,domain=0:1,samples=100,smooth,variable=\x]
         plot ({5.30*\x},{13.2*\x*(1-\x*\x)/((1+\x*\x)^2)});
    \node[below left] at (0,0) {\(0\)};
    \fill[ember] (1.42013,2.85788) circle (2pt);
    \fill[ember] (3.060,2.85788) circle (2pt);
    \draw[ember,fill=white,line width=.85pt] (5.3,0) circle (2.05pt);
    \node[below=2pt] at (1.42013,0) {\(x_1\)};
    \node[below=2pt] at (3.060,0) {\(x_2\)};
    \node[below=2pt] at (5.30,0) {\(1\)};
    \node[dlabel] at (2.65,-.90) {Real coordinate after projection};
  \end{scope}
\end{tikzpicture}
\figcap{The projection \(g_J\) of \(K_I\) onto \(\CC_J\) retains only the real part of \(K_I(x)\). Thus \(g_J(x_1)=g_J(x_2)=\sqrt3/8\) for \(x_1=2-\sqrt3\) and \(x_2=1/\sqrt3\) (Example~\ref{ex:fold}).}\label{fig:projection}
\end{figure}
\endgroup Our main results are as follows.
\begin{theorem}[Growth and the first coefficients]\label{thm:growth}
If \(f\in\sh\) and \(|q|=r<1\), then
\begin{equation}\label{eq:growth}
          \frac{r}{(1+r)^2}\le |f(q)|\le\frac{r}{(1-r)^2}.
\end{equation}
We also have \(f(\BB)\supseteq(2+|a_2|)^{-1}\BB\supseteq\tfrac14\BB\) and
\begin{equation}\label{eq:coeff}
             |a_2|\le2,\qquad |a_3-a_2^2|\le1.
\end{equation}
The functions \(K_u\) are precisely those attaining either bound in \eqref{eq:growth} at a nonzero point. They are also the only functions with \(|a_2|=2\). Equality \(|a_3-a_2^2|=1\) holds if and only if there are unit quaternions \(u_1,u_2\) such that
\begin{equation}\label{eq:family}
        a_n=\sum_{j=0}^{n-1}u_2^j u_1^{\,n-1-j}\qquad(n\ge1).
\end{equation}
Every such pair gives a member of \(\sh\). All constants are sharp.
\end{theorem}

The two inequalities in \eqref{eq:coeff} are the Bieberbach bound and the Zalcman inequality for \(n=2\), respectively. The distinction between their equality cases is already visible in \eqref{eq:family}. Taking \(u_1=u_2=u\) gives \(K_u\), whereas distinct \(u_1,u_2\) give \(|a_2|=|u_1+u_2|<2\).

\begin{theorem}[Coefficient asymptotics]\label{thm:hayman}
For \(f\in\sh\), let \(M_f(r)=\max_{|q|=r}|f(q)|\). Both limits below exist, and
\begin{equation}\label{eq:index}
     d(f)=\lim_{r\uparrow1}(1-r)^2M_f(r)
         =\lim_{n\to\infty}\frac{|a_n|}{n}\le1 .
\end{equation}
We have \(d(f)=1\) if and only if \(f=K_u\) for some unit quaternion \(u\).
\end{theorem}

The sharp constants agree with those in the plane. As Table~\ref{tab:methods} indicates, we use injectivity on the whole ball both to compare pairs of roots and to count preimages along real lines.

\begin{table}[!htb]
\centering \small \caption{Planar and quaternionic arguments. Here \(c_j\) is the coefficient of \(z^j\) in the reciprocal expansion of Theorem~\ref{thm:uniform}\textup{(iii)} or its planar counterpart.} \label{tab:methods} \medskip \setlength{\tabcolsep}{5pt} \renewcommand{\arraystretch}{1.12}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.285\linewidth}
  >{\raggedright\arraybackslash}p{.302\linewidth}
  >{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{In the plane} & \textbf{On the ball} & \textbf{In this proof}\\
\midrule
The area theorem bounds the exterior coefficients by
\(\sum j|c_j|^2\le1\).
& A curve on a slice can have a nonplanar image. Projection may
destroy injectivity.
& Disjoint image spheres yield a quadratic form. A spectral estimate
gives \(\sum |c_j|^2\le1\).\\
\addlinespace[5pt]
A disk automorphism moves the base point to any interior point.
& Ordinary precomposition with a nonreal change of base point can
destroy slice regularity.
& Two roots over a complex target control growth. Real changes of base
point give distortion on the diameter.\\
\addlinespace[5pt]
A disk rotation takes a chosen boundary point to~\(1\).
& A rotation of the parameter disk need not respect conjugation.
A nonreal point comes with its conjugate.
& We treat \(1\) and \(-1\) separately and locate a conjugate pair
by comparing nearby radii.\\
\addlinespace[5pt]
The Milin inequalities lead to individual coefficient bounds.
& The regular product versions of the Milin and Robertson
inequalities fail \cite{HL}.
& Integrating the number of preimages along real lines controls
the circular means needed in Cauchy's formula.\\
\bottomrule
\end{tabularx}
\end{table}

\begin{samepage}
The first two nontrivial coefficients give a lower bound for the gap \(1-d(f)\). For \(0\le\kappa\le1\) put
\[
      \mu(\kappa)=1+\frac{(1-\kappa)^3}{373248}.
\]

\begin{corollary}\label{cor:loss}
Let \(f\in\sh\) and \(\kappa=|a_3-a_2^2|\). If \(\kappa<1\), then
\begin{equation}\label{eq:loss}
   |f(q)|\le\frac{|q|}{\mu(\kappa)(1-|q|)^2}\quad(\tfrac12\le|q|<1),
   \qquad d(f)\le\frac1{\mu(\kappa)}<1 .
\end{equation}
If \(\kappa=1\), then \(d(f)\le|a_2|/2\).
\end{corollary}
\end{samepage}

We have not optimized the numerical constant in \(\mu\).

Xu and Ren \cite{XR} asked whether \(|a_n|\le n\) for every \(f\in\sh\) and every \(n\ge2\). The equality case in Theorem~\ref{thm:hayman} is important here. Convergence to one alone would give no information about the sign of \(|a_n|-n\).

\begin{corollary}\label{cor:eventual}
For each \(f\in\sh\) there is an integer \(n_f\) such that \(|a_n|\le n\) for \(n\ge n_f\). Unless \(f\) is a Koebe function, there is an \(\varepsilon_f>0\) such that \(|a_n|\le(1-\varepsilon_f)n\) for all \(n\ge n_f\).
\end{corollary}

Indeed, outside the Koebe family one can take \(\varepsilon_f=(1-d(f))/2\), or use the explicit upper bound for \(d(f)\) in Corollary~\ref{cor:loss}. For \(K_u\) we have \(|a_n|=n\) at every order. The threshold \(n_f\) may depend on \(f\), so the question for all functions and all orders remains open.

The following estimates hold uniformly over \(\sh\).

\begin{theorem}[Uniform bounds]\label{thm:uniform}
Let \(f\in\sh\).
\begin{enumerate}
\item[\textup{(i)}] For every \(n\ge2\),
\[
                 |a_n|<\frac{4\mathrm e}{\pi}\,n .
\]
\item[\textup{(ii)}] For real \(t\), \(|t|<1\), the derivative \(f'(t)=\sum_{n\ge1}nt^{n-1}a_n\) satisfies
\begin{equation}\label{eq:distortion}
   \frac{1-|t|}{(1+|t|)^3}\le|f'(t)|\le\frac{1+|t|}{(1-|t|)^3}.
\end{equation}
Equality in either estimate at some \(t\ne0\) occurs only for \(K_1\) and \(K_{-1}\). For \(0<|t|<1\) we also have the sharp estimates
\begin{equation}\label{eq:logder}
   \frac{1-|t|}{1+|t|}\le\frac{|t|\,|f'(t)|}{|f(t)|}
                      \le\frac{1+|t|}{1-|t|},
\end{equation}
and the functions \(t\mapsto(1-t)^2|f(\pm t)|/t\) are nonincreasing on \((0,1)\).
\item[\textup{(iii)}] Let \(F(z)=\sum_{n\ge1}z^na_n\) be the stem of \(f\), and write its algebraic inverse as \(F(z)^{-1}=z^{-1}-a_2+\sum_{j\ge1}z^jc_j\), where \(z\) commutes with the quaternions. Then \(\sum_{j\ge1}|c_j|^2\le1\). In particular,
\[
  |a_2^2-a_3|^2+|a_2a_3+a_3a_2-a_2^3-a_4|^2\le1 .
\]
The constant one is sharp.
\end{enumerate}
\end{theorem}

One can also read the direction of maximal growth from the coefficients. If \(d(f)>0\), the angle in \(\RR^4\) between \(a_n\) and \(a_{n+1}\) tends to the argument of the unique point of maximal growth of the stem on the closed upper semicircle (Corollary~\ref{cor:angle}).

\subsection{The role of the slices}

If \(f\in\sh\) maps \(\BB\cap\CC_I\) into \(\CC_I\), its restriction is an ordinary univalent holomorphic function. All the coefficients then belong to \(\CC_I\), and de Branges' theorem \cite{dB} applies directly. Ren and Wang \cite[Theorems 4.7 and 4.10]{RW} used a convex combination identity to extend growth and covering estimates from a preserved slice to the ball.

Gal, Gonz\'alez-Cervantes and Sabadini \cite{GGS} proved criteria for univalence and obtained the Bieberbach bound for a subclass of slice regular functions. They also studied subordination, starlikeness and convexity on the ball \cite{GGSgeom}. Xu and Ren \cite{XR} proved the Bieberbach bound for slice starlike and slice close-to-convex functions. For further coefficient estimates see Gori and Vlacci \cite{GV}.

A classical route to the growth theorem starts with the area theorem. For a normalized planar map \(g\) one applies it to the reciprocal of the odd function \(\sqrt{g(z^2)}\) to obtain \(|a_2|\le2\), then moves the base point by disk automorphisms \cite{Duren}. For a general \(f\in\sh\) the difficulty arises already at the first step. The restriction to a slice takes values in a complex vector space of dimension two, and its boundary curves need not be planar. Projecting onto the slice restores a scalar function. It may also identify two points, even for a Koebe function.
\begin{example}\label{ex:fold}
Let \(I\) and \(J\) be perpendicular unit imaginary quaternions. By Section~\ref{sec:radial}, \(K_I\) is injective on \(\BB\). On \(\CC_J\) the terms of even degree in \(K_I\) are perpendicular to \(\CC_J\). The orthogonal projection onto \(\CC_J\) is therefore
\[
       g_J(z)=\sum_{k\ge0}(-1)^k(2k+1)z^{2k+1}
            =\frac{z(1-z^2)}{(1+z^2)^2}.
\]
The loss of injectivity is visible on the positive real radius. Write \(x=\tan(t/2)\), \(0<t<\pi/2\). Then
\[
       K_I(x)=\frac{\sin(2t)}4+I\,\frac{1-\cos(2t)}4 .
\]
The image traces the semicircle in Figure~\ref{fig:projection}. At \(x_1=2-\sqrt3\) and \(x_2=1/\sqrt3\) we have \(g_J(x_1)=g_J(x_2)=\sqrt3/8\).
\end{example}

The same phenomenon occurs for functions that preserve no slice. Fix \(x_2<\rho<1\). By Lemma~\ref{lem:realroots} the map \(q\mapsto K_I(\rho q)/\rho\) has nonsingular real differential on the closed ball. Compactness and injectivity give a positive lower Lipschitz bound there. Adding \(\epsilon q^3J\) preserves injectivity for small real \(\epsilon\), since the added term has Lipschitz constant at most \(3|\epsilon|\). For \(\epsilon\ne0\) the second and third coefficients do not commute. A preserved slice would contain both coefficients, as one sees by differentiating on the real axis. Yet projection onto \(\CC_{IJ}\) still identifies the values at \(x_1/\rho\) and \(x_2/\rho\).

There is a separate obstruction to the use of logarithmic coefficients. In the plane the Milin inequalities imply the Robertson inequalities for the odd square root, and these in turn imply the Bieberbach bounds \cite{dB}. Hu and Lian \cite{HL} give counterexamples to both families of inequalities when the logarithm and square root are defined using the regular product.

\subsection{The method of proof}

The difficulty in Figure~\ref{fig:projection} suggests looking for a preimage before choosing a projection. Given \(Q\in\HH\), which sphere \(\{x+yI:I^2=-1\}\) contains its preimage? Identify \(\HH\) with \(\RR^4\subset\CC^4\) and put \(N(X)=\sum_{j=0}^3 X_j^2\). For a map with stem \(G\), we solve \(N(G(z)-Q)=0\). The two roots \(x\pm\ii y\) represent a single sphere. Injectivity allows only one such sphere, and Lemma~\ref{lem:realroots} gives exactly two roots, counted with multiplicity, for every attained value.

For the growth problem we invert the image and translate it by \(a_2\). The resulting map has a pole at the origin and omits \(a_2\). In the plane one could now apply the area theorem. On the ball the images of distinct source spheres are disjoint. Testing this disjointness against pairs of Poisson kernels gives a quadratic form that bounds the sum of the squares of the reciprocal coefficients.

To estimate \(|f(q)|\), we move the target off \(\RR^4\). Over a complex target there may be more than two roots, and they need no longer be conjugate. Theorem~\ref{thm:pair} compares the arguments of any two of them. Start with two simple conjugate roots and move the target in an imaginary direction. The rate of change of the sum of their arguments measures the variation of the preimage radius \(r\) on the real target space. We obtain a \(1\)-Lipschitz extension of \(r+r^{-1}\) to \(\RR^4\). Comparing its values at \(a_2\) and at \(a_2+f(q)^{-1}\) gives the sharp upper growth bound.

Cauchy's estimate applied to \eqref{eq:growth} gives only \(|a_n|=O(n^2)\). To save a power of \(n\) we need an integral mean. This time we keep the target real and integrate Jensen's formula as the target runs along a line. Each value contributes at most two roots. This gives the linear bound. For the sharp asymptotics we also need to locate the roots, since the large values of the stem are concentrated on short arcs.

Two planar tools reappear in the proof. Real disk automorphisms give distortion on the diameter in Section~\ref{sec:distortion}. Section~\ref{sec:nonreal} resolves the projection problem in Figure~\ref{fig:projection} locally. Near a nonreal point of maximal growth we find a univalent scalar projection on a disk large enough to apply the planar quarter theorem.

\subsection*{Organization of the paper}

Figure~\ref{fig:organization} traces the two arguments from the description of image spheres in Section~\ref{sec:prelim}. The square sum in Section~\ref{sec:square} and the comparison in Sections~\ref{sec:radial}--\ref{sec:separated} give the equality cases in Section~\ref{sec:strict}. Sections~\ref{sec:real} and~\ref{sec:nonreal} describe the function on short arcs near its points of maximal growth. Section~\ref{sec:coefficients} controls the rest of the circle and proves Theorem~\ref{thm:hayman} and the uniform estimate in Theorem~\ref{thm:uniform}\textup{(i)}.

\begin{figure}[!htb]
\centering \newcommand{\sectionlink}[2]{\hyperref[#1]{\S\ref*{#1}\quad #2}}
\begin{tikzpicture}[
  font=\small, text=ink, line cap=round, line join=round,
  topic/.style={align=center,inner xsep=3pt,inner ysep=4pt,
                minimum height=1.08cm,minimum width=6.85cm,
                draw=slate!65,line width=.45pt,fill=slate!3},
  route/.style={draw=slate!90,line width=.7pt,
                -{Stealth[length=4.5pt,width=4pt]}},
  lefttopic/.style={topic,fill=sea!4,draw=sea!68},
  righttopic/.style={topic,fill=ember!4,draw=ember!70}
]
\node[topic,minimum width=8.35cm] (spheres) at (0,0)
  {\textbf{\sectionlink{sec:prelim}{Image spheres and real targets}}\\[2pt]
   \(N(G(z)-Q)=0\), \(\ Q\in\RR^4\)};
\node[lefttopic] (square) at (-3.72,-1.8)
  {\textbf{\sectionlink{sec:square}{Exterior coefficients}}\\[2pt]
   \(\sum_{j\ge1}|c_j|^2\le1\)};
\node[righttopic] (pair) at (3.72,-1.8)
  {\textbf{\sectionlink{sec:radial}{Growth from two roots}}\\[2pt]
   \sectionlink{sec:separated}{The maximum principle}};
\node[lefttopic] (strict) at (-3.72,-3.7)
  {\textbf{\sectionlink{sec:strict}{Strict growth and equality}}\\[2pt]
   \(|a_2|=2\ \Longleftrightarrow\ f=K_u\) for some \(u\)};
\node[righttopic] (limits) at (3.72,-3.7)
  {\textbf{\sectionlink{sec:real}{Rescaling at \(1\) and \(-1\)}}\\[2pt]
   \sectionlink{sec:nonreal}{Rescaling at a conjugate pair}};
\node[topic,minimum width=9.6cm,minimum height=1.20cm] (coeff) at (0,-5.58)
  {\textbf{\sectionlink{sec:coefficients}{Jensen's formula along real lines}}\\[2pt]
   \(\lim_{r\uparrow1}(1-r)^2M_f(r)=\lim_{n\to\infty}|a_n|/n=d(f)\)};
\draw[route] ([xshift=-2.40cm]spheres.south) -- (square.north);
\draw[route] ([xshift= 2.40cm]spheres.south) -- (pair.north);
\draw[route] (square.south) -- (strict.north);
\draw[route] ([xshift=-2.20cm]pair.south) -- ([xshift=2.20cm]strict.north);
\draw[route] (pair.south) -- (limits.north);
\draw[route] (strict.south) -- ([xshift=-2.40cm]coeff.north);
\draw[route] (limits.south) -- ([xshift= 2.40cm]coeff.north);
\end{tikzpicture}
\figcap{In Section~\ref{sec:coefficients} the local limits and the integrated root count yield the two limits in Theorem~\ref{thm:hayman}. The strict growth estimate in Section~\ref{sec:strict} gives the equality case.}\label{fig:organization}
\end{figure}

\section{Preliminaries}\label{sec:prelim}

We use one complex parameter for each conjugacy class in the ball. Its image under a slice regular map is a sphere, possibly a single point. We first describe these spheres, then recover the parameter from a point on one of them. The last step explains why inversion preserves the preimage radius.

\subsection{Stems and their image spheres}

Let \(\SSph=\{I\in\HH:I^2=-1\}\) and let \(\DD\) be the complex unit disk. A differentiable function \(f:\BB\to\HH\) is slice regular if on every slice \(\CC_I\), \(I\in\SSph\), it satisfies
\[
               (\partial_x+I\partial_y) f(x+Iy)=0.
\]
On a ball centered at the origin this is equivalent to having a convergent power series in \(q\) with right quaternionic coefficients \cite{GSS}.

We follow the stem description of Ghiloni and Perotti \cite{GP}. Identify \(\HH\) with \(\RR^4\) and denote its real unit by \(e=1\). The scalar \(\ii\) in the complexification \(\CC^4\) commutes with every quaternion. We write \(\re X,\im X\in\RR^4\) for the real and imaginary parts of \(X\in\CC^4\) and reserve \(\qre q=e\cdot q\) for the scalar part of a quaternion. Our dot product is complex bilinear,
\[
     X\cdot Y=\sum_{j=0}^3 X_jY_j,\qquad
     N(X)=X\cdot X,\qquad |X|^2=X\cdot\overline X .
\]
In particular \(N\) is holomorphic, and \(|X|\) is the Hermitian norm. We call \(X\) \emph{null} if \(N(X)=0\). A bar denotes complex conjugation. Quaternionic conjugation extends complex linearly to \(X\mapsto X^c\), with \(XX^c=X^cX=N(X)e\).

A holomorphic map \(G\) on a conjugation-invariant domain is of \emph{real type} if \(G(\bar z)=\overline{G(z)}\). Write \(G(z)=A+\ii B\) for \(z=x+\ii y\), with \(A,B\in\RR^4\). We use square brackets for the quaternionic function induced by \(G\),
\[
                     G[x+Iy]=A+IB,\qquad I\in\SSph.
\]
For \(f\in\sh\) its stem is \(F(z)=\sum_{n\ge1}z^n a_n\), so \(F[q]=f(q)\). The convention \(y\ge0\) assigns a unique parameter \(z\) to each conjugacy class of quaternions.

As \(I\) varies, \(IB\) fills the sphere of radius \(|B|\) in \(B^\perp\). Expanding \(N(A+\ii B-Q)\) gives a convenient description of the same set after translation by \(A\). For \(X=A+\ii B\), put
\begin{equation}\label{eq:sphere}
 \cS_X=\{Q\in\RR^4:N(X-Q)=0\}
      =\{A+E:E\cdot B=0,\ |E|=|B|\}.
\end{equation}
For \(B\ne0\) this is a round two-sphere in the affine three-plane \(A+B^\perp\). Its point \(A+E\) determines \(I=EB^{-1}\). For \(B=0\) it reduces to \(A\). Thus injectivity of \(G[\,\cdot\,]\) has two consequences. The vector \(\im G(z)\) never vanishes off the real axis, and the spheres for distinct parameters with nonnegative imaginary part are disjoint.

Write \(\bstar{X}\) and \(\sigma_-(X)\) for the largest and smallest distances from \(0\) to points of \(\cS_X\). By maximizing and minimizing \(A\cdot E\) in \eqref{eq:sphere}, we find
\begin{align}
 \bstar{X}^{\,2}&=|A|^2+|B|^2+2|A\wedge B|,\notag\\
 \sigma_-(X)^2&=|A|^2+|B|^2-2|A\wedge B|,\qquad
 \bstar{X}\,\sigma_-(X)=|N(X)| . \label{eq:sv}
\end{align}
We use the Euclidean norm on exterior powers. In particular, \(|A\wedge B|^2=|A|^2|B|^2-(A\cdot B)^2\).

Later we will need a scalar projection that attains the largest modulus on a given sphere. The appropriate dual formula is
\begin{equation}\label{eq:dual}
      \bstar{X}=\max_{N(L)=0,\ |L|=\sqrt2}|L\cdot X|.
\end{equation}
Multiplication by a complex phase and a real orthogonal change of coordinates preserve both sides. The phase can be chosen to make the real and imaginary parts orthogonal, by diagonalizing their two-by-two Gram matrix. We may thus write \(X=a e_1+\ii b e_2\) in an orthonormal basis with \(a\ge b\ge0\). The real and imaginary parts of each admissible \(L\) are orthonormal, so \(|L\cdot e_j|\le1\). The choice \(L=e_1-\ii e_2\) attains \(a+b\), as required. In particular, \(\bstar{\cdot}\) is a complex norm and
\[
       |X|\le\bstar{X}\le\sqrt2\,|X|,\qquad
       M_f(r)=\max_{|z|=r}\bstar{F(z)}.
\]
Taking the maximum of the scalar projections in \eqref{eq:dual} also gives the maximum principle for \(\bstar{F}\).

\subsection{Real targets and the inverse differential}

The reciprocal will have a pole at the origin. We therefore work with \(F\) and also with stems on \(\DD^*=\DD\setminus\{0\}\) of the form
\begin{equation}\label{eq:outer}
            M(z)=e/z+c_0+\sum_{j\ge1}z^j c_j,\qquad c_j\in\HH .
\end{equation}
We call \(M\) an \emph{exterior stem} if \(M[\,\cdot\,]\) is injective on \(\BB\setminus\{0\}\), and \emph{centered} if in addition \(c_0=0\). We will use \(M\) for such a stem and \(M_f(r)\) for the maximum modulus of \(f\).

A \emph{real target} is a vector \(Q\in\RR^4\subset\CC^4\). As a quaternion it may have a nonzero imaginary part. By \eqref{eq:sphere}, \(N(G(z)-Q)=0\) holds precisely when \(Q\) belongs to the sphere \(\cS_{G(z)}\).

For comparison, if \(G(z)=g(z)e\) and \(Q=ae+bI\) with \(a,b\in\RR\), then
\[
    N(G(z)-Q)=\big(g(z)-a-\ii b\big)\big(g(z)-a+\ii b\big).
\]
Here the two factors are the ordinary planar equations for a value and its reflection. In the general case we can still count the roots and differentiate the upper half-plane root with respect to the target. This derivative plays the role of the derivative of a planar inverse function.

\begin{lemma}\label{lem:realroots}
Let \(G=F\) for \(f\in\sh\), or let \(G\) be an exterior stem. Then
\[
  N(G(z)-G(w))\ne0\quad(z\ne w),\qquad N(G'(z))\ne0 .
\]
For a real target \(Q\) in the image, \(N(G(\cdot)-Q)\) has exactly two zeros counted with multiplicity. They are either simple conjugate zeros or a double real zero. The associated quaternionic function is a real analytic local diffeomorphism.

If \(z\) is the upper half-plane zero, put \(B=\im G(z)\) and
\[
       j=(G(z)-Q)\cdot G'(z),\qquad
       m_G(z,Q)=\frac{|j|}{|B|}.
\]
The local inverse parameter \(Z\), defined by \(Z(Q)=z\), satisfies
\begin{equation}\label{eq:inverse-diff}
  D Z_Q(h)=\frac{(G(z)-Q)\cdot h}{j},\qquad
  \|D Z_Q\|_{\op}=\frac{1}{m_G(z,Q)} .
\end{equation}
The gradients of \(\re Z\) and \(\im Z\) are orthogonal and have this same length.
\end{lemma}

\begin{proof}
The point to check is multiplicity. Injectivity gives at most one parameter in the closed upper half-disk, but a count with multiplicity requires some care.

\proofstep{Differences and derivatives} If \(C+\ii D=G(z)-G(w)\) is null, then \(C\perp D\) and \(|C|=|D|\). Choose \(I\in\SSph\) with \(C+ID=0\). The two source points represented by \(z,w\) on that slice have equal images, so \(z=w\). For nonzero increments \(h\to0\) apply Hurwitz's theorem on compact subdomains to
\[
           N\left(\frac{G(z+h)-G(z)}{h}\right).
\]
The limit \(N(G')\) cannot vanish identically. Its value at \(0\) is one when \(G=F\), while for an exterior stem its principal term is \(z^{-4}\).

\proofstep{Multiplicity of a real target} At a real zero \(x\) the first nonzero term is \(|G'(x)|^2(z-x)^2\). Suppose instead that a nonreal zero \(z\) has order \(k\ge2\), with leading coefficient \(c\ne0\). Choose \(h\in\RR^4\) with \((G(z)-Q)\cdot h\ne0\). As \(\epsilon\downarrow0\),
\[
 \epsilon^{-1}N\big(G(z+\epsilon^{1/k}t)-Q-\epsilon h\big)
        \longrightarrow c t^k-2(G(z)-Q)\cdot h
\]
locally uniformly in \(t\). The polynomial on the right has \(k\) distinct roots. For small \(\epsilon\), Rouch\'e's theorem gives \(k\) distinct parameters near \(z\) for the same real target. They all lie in the same half-disk, contrary to injectivity.

\proofstep{The inverse differential} Differentiate \(N(G(Z(Q))-Q)=0\) at a simple root. This gives the formula for \(D Z_Q\) in \eqref{eq:inverse-diff}. The real and imaginary parts of \(G(z)-Q\) are perpendicular and have length \(|B|\). Division by \(j\) rotates and scales these two rows, proving the norm formula. With \(A=\re G(z)\), the identity \(I=(Q-A)B^{-1}\) recovers the remaining part of the preimage analytically. At a real source point \(x\) the real differential is right multiplication by the nonzero quaternion \(G'(x)\).
\end{proof}

\subsection{Inverting the image spheres}

In the complexified quaternion algebra, \(X^{-1}=X^c/N(X)\) exists precisely when \(N(X)\ne0\). Throughout the paper \(F^{-1}\) denotes this algebraic inverse taken pointwise. We use \(Z\) for a local inverse parameter as in Lemma~\ref{lem:realroots}.

Since \(f\) takes the value \(0\) only at \(0\), \(F^{-1}\) exists on \(\DD^*\). For a nonzero quaternion \(W\), multiplicativity of \(N\) gives
\begin{equation}\label{eq:inversion}
      N(F^{-1}-W^{-1})=\frac{N(F-W)}{N(F)|W|^2}.
\end{equation}
Thus inversion carries \(\cS_{F(z)}\) onto \(\cS_{F(z)^{-1}}\). Disjoint spheres remain disjoint, and a nondegenerate sphere cannot collapse. This proves that
\begin{equation}\label{eq:centered}
        M(z)=F(z)^{-1}+p
           =e/z+z(a_2^2-a_3)+O(z^2),\qquad p=a_2,
\end{equation}
is a centered exterior stem. Its image omits the point \(p=a_2\).

For later use, suppose \(|q|=r>0\). The point \(p+f(q)^{-1}\) belongs to the sphere of \(M\) with the same complex parameter as \(q\). In particular its preimage has modulus \(r\). The imaginary unit of that preimage may have changed. This is why we apply \eqref{eq:inversion} to the entire image sphere.

\section{A square sum for the exterior coefficients}\label{sec:square}

For a planar exterior map, the area theorem estimates the coefficients by computing the area enclosed by an image curve. Here the geometric information available on the boundary is the disjointness of the image spheres. We will use it to estimate the same coefficients without the area weights.

The extremal examples come from the Joukowski map. We call a stem of the form
\[
                  M(z)=e/z+c_0+zc,\qquad |c|=1,
\]
a \emph{Joukowski stem}. Each is an exterior stem. Indeed, for distinct nonzero \(q,q'\in\BB\),
\[
    |q^{-1}-(q')^{-1}|=\frac{|q-q'|}{|q|\,|q'|}>|q-q'|
                       =|(q-q')c|.
\]

\begin{theorem}\label{thm:square}
If \(M\) is an exterior stem \eqref{eq:outer}, then
\begin{equation}\label{eq:square}
                       \sum_{j\ge1}|c_j|^2\le1 .
\end{equation}
If \(|c_1|=1\), then \(M(z)=e/z+c_0+zc_1\).
\end{theorem}

If \(|c_1|=1\), the first term exhausts the sum, proving the second assertion. When all the \(c_j\) lie in one slice, the planar area theorem gives the stronger bound \(\sum_{j\ge1}j|c_j|^2\le1\) \cite{Duren}. In the general case the unweighted sum in \eqref{eq:square} has a useful interpretation. It occurs in the \(L^2\) norm of the imaginary part of the boundary values of \(M\). The goal is therefore to estimate the radii of the image spheres in \(L^2\).

We first translate the target so that \(c_0=0\). This leaves all \(c_j\), \(j\ge1\), unchanged. Until the last step we assume that \(M\) extends as an exterior stem to a larger punctured disk. In particular, Lemma~\ref{lem:realroots} applies at the unit circle. Use the boundary coordinates
\[
   z=\mathrm e^{-\ii\theta},\quad w=\mathrm e^{-\ii\phi},\qquad
   s=z+z^{-1}=2\cos\theta,\quad a=w+w^{-1}=2\cos\phi .
\]
Write \(M(w)=X_w+\ii Y_w\) and \(R_w=|Y_w|\), and use the same notation at \(z\). Real type makes \(X_w\) even and \(Y_w\) odd in \(\phi\). Thus \(n_w=R_w/|\sin\phi|\) extends smoothly to a positive function with values \(|M'(\pm1)|\) at the endpoints. The vector \(E_w=Y_w/(n_w\sin\phi)\) is smooth, even and of unit length. On \(0<\phi<\pi\) we have \(Y_w=R_w E_w\). We write \(\dd m\) for normalized angular measure on a full circle.

\subsection{A bound from disjoint image spheres}

The parameter \(w\) and its reflection \(1/w\) give the same sphere. To compare this sphere with the one at \(z\), we retain the two corresponding values of the quadratic form. For \(|z|=|w|=1\) put
\[
  \mathcal C=N(M(z)-M(w)),\qquad \mathcal D=N(M(z)-M(1/w)),
\]
\[
  \Xi=\frac{\tfrac12(|\mathcal C|^2+|\mathcal D|^2)-8R_z^2R_w^2}
           {\mathcal C\,\overline{\mathcal D}}
     =\frac12\left(\frac{\mathcal D}{\mathcal C}
         +\frac{\overline{\mathcal C}}{\overline{\mathcal D}}\right)
         -\frac{8R_z^2R_w^2}{\mathcal C\,\overline{\mathcal D}} .
\]
The denominator can vanish only at \(w=z\) or \(w=\bar z\). These are exactly the pairs with \(s=a\). The last term in \(\Xi\) accounts for the radii of both spheres.

\begin{lemma}\label{lem:phase}
We have \(|\Xi|\le1\) whenever \(s\ne a\).
\end{lemma}

\begin{proof}
We express an intersection of the spheres as a linear system with one length constraint. Put \(X=X_z-X_w\), \(Y=Y_z\) and \(V=Y_w\). Then
\begin{align*}
 \mathcal C&=|X|^2-|Y|^2-|V|^2+2Y\cdot V+2\ii X\cdot(Y-V),\\
 \mathcal D&=|X|^2-|Y|^2-|V|^2-2Y\cdot V+2\ii X\cdot(Y+V).
\end{align*}
Let \(\mathcal G\) be the Gram matrix of \(X,Y,V\) and \(\mathbf b=(\frac12(|X|^2+|V|^2-|Y|^2),X\cdot Y,0)^{\mathsf T}\). A point \(X_w+T\) belongs to both image spheres exactly when
\[
   (T\cdot X,\ T\cdot Y,\ T\cdot V)^{\mathsf T}=\mathbf b,\qquad |T|^2=|V|^2.
\]
If \(\mathcal G\) is invertible, the shortest solution of the linear system has squared length \(\mathbf b^{\mathsf T}\mathcal G^{-1}\mathbf b\). Adding a vector perpendicular to \(X,Y,V\) realizes every larger length. Disjointness therefore implies \(\mathbf b^{\mathsf T}\mathcal G^{-1}\mathbf b>|V|^2\). If \(\mathcal G\) is singular, its adjugate is positive semidefinite. Expanding by the last row and column gives in either case
\[
  \Delta_0=\det\begin{pmatrix}\mathcal G&\mathbf b\\
             \mathbf b^{\mathsf T}&|V|^2\end{pmatrix}\le0 .
\]
The sign in this determinant is precisely the one needed for \(\Xi\). Expansion in the six inner products gives
\[
  |\mathcal C\mathcal D|^2-
  \left(\tfrac12(|\mathcal C|^2+|\mathcal D|^2)-8|Y|^2|V|^2\right)^2
        =-64\,\Delta_0 ,
\]
which proves the lemma.
\end{proof}

Under \(w\mapsto1/w\) the functions \(\mathcal C,\mathcal D\) are interchanged and \(\Xi\) becomes \(\overline\Xi\). Under \(z\mapsto1/z\) they become \(\overline{\mathcal D}\) and \(\overline{\mathcal C}\), and \(\Xi\) does not change. For bounded functions \(u,v\) of \((z,w)\) define the real bilinear form
\[
  \mathcal P(u,v)=\frac12\iint
      \frac{\re\big(u\bar v-\Xi\,uv\big)}{n_w^2}\,\dd m(z)\,\dd m(w).
\]
Indeed \(\re(\Xi u^2)\le |u|^2\) by Lemma~\ref{lem:phase}, so \(\mathcal P(u,u)\ge0\). We now choose \(u\) so that this positivity gives information about \(R_w\).

\subsection{Cancellation of the residues}

The factor \(s-a\) below cancels the singularities where two parameters describe the same sphere. The other factors allow us to evaluate the circle integrals by residues. For real \(\rho\) with \(0<|\rho|<1\), set
\[
  t_\rho=\rho^{-1}+\rho,\qquad d_\rho=\rho^{-1}-\rho,\qquad
  P_\rho(a)=\frac{d_\rho}{t_\rho-a}=\frac{1-\rho^2}{1-\rho a+\rho^2},
\]
\[
  k_\rho(w)=\frac{N(M(w)-M(\rho))}{(t_\rho-w-w^{-1})^2},\qquad
  u_\rho(z,w)=(s-a)P_\rho(s)k_\rho(w).
\]
Since \(a=2\cos\phi\), \(P_\rho(a)\) is the Poisson kernel at \(\rho\). In \(k_\rho\) both numerator and denominator have a double pole at \(0\) and a double zero at \(\rho\). The quotient is holomorphic near the closed disk, with \(k_\rho(0)=1\).

\begin{lemma}\label{lem:gram}
For \(\rho,\lambda\) as above,
\begin{equation}\label{eq:gram}
  \mathcal P(u_\rho,u_\lambda)
    =\int P_\rho(a)P_\lambda(a)\big(b_\rho b_\lambda-R_w^2\big)\,\dd m(w),
  \qquad
  b_\rho=\frac{2\sin\phi\;E_w\cdot(X_w-M(\rho))}{t_\rho-a} .
\end{equation}
The formula extends continuously to \(\rho=0\), with \(P_0=k_0=1\) and \(b_0=-2\sin\phi\;E_w\cdot e\).
\end{lemma}

\begin{proof}
We may take \(\rho\ne\lambda\) by continuity. The two terms on the right of \eqref{eq:gram} come from integrating in opposite orders. In both calculations we use
\[
      (s-a)^2=\frac{(z-w)^2(1-zw)^2}{z^2w^2}.
\]
For fixed \(z\) on the unit circle, the factors \(\mathcal C\) and \(\overline{\mathcal D}=N(M(1/z)-M(w))\) have double zeros at \(w=z\) and \(w=1/z\), respectively, by Lemma~\ref{lem:realroots}. When \(z=\pm1\) the product has a zero of order four. In either case the factor \((s-a)^2\) cancels these zeros.

\proofstep{Integration in \(w\)} We start with the term of \(\Xi\) containing both radii. Since \(R_w^2=n_w^2\sin^2\phi\), its contribution to \(\mathcal P(u_\rho,u_\lambda)\) is the real part of
\[
  4\iint R_z^2P_\rho(s)P_\lambda(s)\,
     \frac{\sin^2\!\phi\,(s-a)^2k_\rho(w)k_\lambda(w)}
          {\mathcal C\,\overline{\mathcal D}}\,\dd m(w)\,\dd m(z).
\]
On the circle \(\sin^2\phi=-(1-w^2)^2/(4w^2)\). For fixed \(z\) the quotient in the integrand consequently extends holomorphically across the closed disk in \(w\). At \(w=0\) we have \(\mathcal C\,\overline{\mathcal D}\sim w^{-4}\), so the quotient takes the value \(-1/4\). Its mean gives \(-\int R_z^2P_\rho(s)P_\lambda(s)\,\dd m(z)\), the second term in \eqref{eq:gram}.

\proofstep{Integration in \(z\)} The substitution \(z\mapsto1/z\) interchanges the two remaining quotients in \(\Xi\) and leaves \(u_\rho\) unchanged. Including the \(u_\rho\overline{u_\lambda}\) term in \(\mathcal P\), we are left with half the average over \(w\) of \(n_w^{-2}\re\mathcal I(w)\), where
\[
  \mathcal I(w)=\int(s-a)^2P_\rho(s)P_\lambda(s)
    \left(k_\rho\overline{k_\lambda}
       -\frac{\mathcal D}{\mathcal C}\,k_\rho k_\lambda\right)\dd m(z),
\]
and \(k_\rho,k_\lambda\) are evaluated at \(w\). For fixed \(w\) the functions \(\mathcal C,\mathcal D\) are holomorphic in \(z\) on the punctured disk, with double poles at \(0\). An average with respect to \(\dd m\) is the integral against \(\dd z/(2\pi\ii z)\) over the positively oriented circle. The integrand can have poles only at \(0,\rho\) and \(\lambda\).

Only the residue at zero contributes to the real part. To see this, at \(z=\rho\) use \(M(\rho)\in\RR^4\) to write \(\mathcal D/\mathcal C=\overline{k_\rho}/k_\rho\). The bracket becomes \(k_\rho\overline{k_\lambda}-\overline{k_\rho}k_\lambda\), which is purely imaginary, and the remaining factor has a real residue. At \(z=\lambda\) the bracket vanishes. Finally, as \(z\to0\), \(\mathcal D/\mathcal C\to1\) and \((s-a)^2P_\rho(s)P_\lambda(s)\to d_\rho d_\lambda\). Hence
\[
   \re\mathcal I(w)=\re\big(d_\rho d_\lambda
       k_\rho(\overline{k_\lambda}-k_\lambda)\big)
       =2d_\rho d_\lambda\,\im k_\rho\,\im k_\lambda .
\]
Here \(\im N(M(w)-M(\rho))=2Y_w\cdot(X_w-M(\rho))\), so that
\[
   \frac{d_\rho\im k_\rho(w)}{n_w}
      =\frac{2d_\rho\sin\phi\;E_w\cdot(X_w-M(\rho))}{(t_\rho-a)^2}
      =P_\rho(a)b_\rho .
\]
This gives the first term in \eqref{eq:gram}. The formulas at zero follow by taking the limit, since \(\rho M(\rho)\to e\).
\end{proof}

Since \eqref{eq:gram} includes the mixed terms with \(\rho\ne\lambda\), it gives a nonnegative quadratic form on the real span of the \(u_\rho\). A separate estimate for each Poisson kernel would leave the cross terms uncontrolled.

\subsection{A spectral gap}

The two factors in \eqref{eq:gram} suggest looking for an operator that sends \(R_wP_\rho(a)\) to \(-b_\rho P_\rho(a)\). For a scalar holomorphic function, the boundary relation between real and imaginary parts is diagonal in a Fourier basis. We use that relation componentwise, then take the component along \(E_w\).

On \(L^2(0,\pi)\) with measure \(\dd\phi/\pi\), let \(\Lambda\) be the self-adjoint operator defined by
\[
   \Lambda\sin(j\phi)=j\sin(j\phi)\quad(j\ge1),\qquad
   \operatorname{Dom}\Lambda=H^1_0(0,\pi).
\]
On vector functions it acts componentwise. On the same scalar domain define
\[
  \mathcal T h=E_w\cdot\Lambda(E_w h)
        -\frac{E_w\cdot\partial_\phi X_w}{R_w}\,h .
\]
The coefficient of \(h\) in the last term is bounded, since \(\partial_\phi X_w\) is odd at the endpoints and \(n_w>0\). For the first term extend \(h\) to the circle by odd reflection. Using \(|E_w|=1\), write this term as \(\Lambda h+E_w\cdot[\Lambda,E_w]h\), where the commutator is \(\Lambda(E_w h)-E_w\Lambda h\). Its Fourier matrix has entries \((|j|-|k|)\widehat E(j-k)\). The inequality \(\big||j|-|k|\big|\le |j-k|\) and the summability of \(\sum_\ell |\ell||\widehat E(\ell)|\) give boundedness on \(L^2\). Thus \(\mathcal T\) is a bounded symmetric perturbation of \(\Lambda\). It is self-adjoint and bounded below.

\begin{lemma}\label{lem:gap}
The spectrum of \(\mathcal T\) is contained in \([1,\infty)\).
\end{lemma}

\begin{proof}
Positivity of \(\mathcal P\) will exclude spectrum in \((-1,1)\). To decide on which side the spectrum lies, we will continuously deform \(M\) to the pole \(e/z\).

\proofstep{Action on the test functions} Let \(G(w)=\sum_{j\ge0}g_j w^j\) be holomorphic near the closed disk, with \(g_j\in\RR^4\). Recall that \(w=\mathrm e^{-\ii\phi}\). Thus \(\re G=\sum g_j\cos(j\phi)\) and \(\im G=-\sum g_j\sin(j\phi)\). The boundary relation is \(\Lambda\im G=\partial_\phi\re G\). Apply it to
\[
     G(w)=\frac{d_\rho\,(M(w)-M(\rho))}{t_\rho-w-w^{-1}},
\]
whose singularities are removable. On the circle it is equal to \(P_\rho(a)(X_w-M(\rho)+\ii Y_w)\). Since \(\partial_\phi P_\rho(a)=-2\sin\phi\,P_\rho(a)/(t_\rho-a)\), we get
\[
  \mathcal T(R_wP_\rho(a))
   =E_w\cdot\partial_\phi\big(P_\rho(a)(X_w-M(\rho))\big)
      -P_\rho(a)E_w\cdot\partial_\phi X_w=-P_\rho(a)b_\rho .
\]
The identity extends to \(\rho=0\) by continuity. Given real \(\gamma_i\) and \(u=\sum_i\gamma_i u_{\rho_i}\), the right-hand side of \eqref{eq:gram}, summed with the same coefficients in both variables, is \(\|\mathcal T h\|^2-\|h\|^2\). Thus \(\mathcal P(u,u)\ge0\) gives
\[
   \|\mathcal T h\|\ge\|h\|,\qquad
      h=R_w\sum_i\gamma_iP_{\rho_i}(a).
\]

\proofstep{Passage to the domain} The test functions are dense in the real space \(H_0^1(0,\pi)\). Indeed, the expansion \(P_\rho(a)=1+2\sum_{j\ge1}\rho^j\cos(j\phi)\) shows, by taking derivatives at \(\rho=0\), that all \(R_w\cos(j\phi)\), \(j\ge0\), lie in the closure of their span. Now \(R_w=n_w\sin\phi\) on \((0,\pi)\). The products \(\sin\phi\cos(j\phi)\) span the sine polynomials, which are dense in \(H^1_0(0,\pi)\). Multiplication by \(n_w\) is invertible on this space.

Continuity of \(\mathcal T:H_0^1\to L^2\) extends the norm inequality to every real \(h\) in its domain. For complex \(h\), apply it to the real and imaginary parts and add the squared inequalities. The spectral theorem now excludes \((-1,1)\).

\proofstep{Locating the spectrum} Consider the family of exterior stems
\[
      M_r(w)=rM(rw)=e/w+\sum_{j\ge1}r^{j+1}w^jc_j ,
           \qquad 0\le r\le1 .
\]
At \(r=0\) the right-hand side defines \(M_0(w)=e/w\). Throughout \(0\le r\le1\) these stems extend past the unit circle. The corresponding \(n_w\) and \(E_w\) depend smoothly on \((r,\phi)\), and \(n_w\) has a positive lower bound on this compact parameter set. The commutator estimate therefore gives norm continuity of \(\mathcal T_r-\Lambda\). By the variational characterization, the bottom of the spectrum of \(\mathcal T_r\) is continuous in \(r\).

For \(r=0\), \(E_w=e\), \(\partial_\phi X_w=-e\sin\phi\) and \(R_w=\sin\phi\) on \((0,\pi)\). Hence \(\mathcal T_0=\Lambda+1\) has lowest eigenvalue two. The interval \((-1,1)\) stays free of spectrum for every \(r\), so the lower endpoint remains at least one.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:square}]
The constant Poisson kernel now suffices. At \(\rho=0\) the calculation in Lemma~\ref{lem:gap} gives \(\mathcal T R_w=2\sin\phi\,E_w\cdot e\). Applying the spectral lower bound to \(R_w\) yields
\[
   \int_0^\pi|Y_w|^2\,\frac{\dd\phi}\pi
      \le\langle R_w,\mathcal TR_w\rangle
      =\int_0^\pi2\sin\phi\;e\cdot Y_w\,\frac{\dd\phi}\pi .
\]
Here \(Y_w=e\sin\phi-\sum_{j\ge1}c_j\sin(j\phi)\). By orthogonality the two sides are \(\frac12(1-2e\cdot c_1+\sum_{j\ge1}|c_j|^2)\) and \(1-e\cdot c_1\). The terms involving \(e\cdot c_1\) cancel, giving \eqref{eq:square}. For a general exterior stem, apply the bound to \(M_r\) with \(r<1\). The resulting sum is \(\sum_{j\ge1}r^{2j+2}|c_j|^2\). Letting \(r\uparrow1\) completes the proof.
\end{proof}

For \(f\in\sh\) the centered reciprocal in \eqref{eq:centered} satisfies \eqref{eq:square}. Comparing coefficients in \(F^{-1}F=1\), with the order of multiplication left intact, gives
\[
   c_1=a_2^2-a_3,\qquad c_2=a_2a_3+a_3a_2-a_2^3-a_4 .
\]
This proves Theorem~\ref{thm:uniform}\textup{(iii)} and the Zalcman inequality in \eqref{eq:coeff}. For \(K_u\) the inverse stem is \(e/z-2u+zu^2\), so the constant one is sharp. We check injectivity of \(K_u\) in Section~\ref{sec:radial}.

The square sum omits the constant coefficient of \(F^{-1}\). That coefficient is \(-a_2\). To estimate it we now turn to the point \(a_2\) omitted by the centered reciprocal.

\section{A comparison for two roots}\label{sec:radial}

For the planar Koebe function the centered reciprocal is \(1/K(z)+2=z+z^{-1}\). Its values on the positive radius are \(r+r^{-1}\). We will recover this same quantity for a general exterior stem by following the two roots that represent one quaternionic preimage.

Let \(M\) be an exterior stem. For \(P\in\CC^4\) consider
\begin{equation}\label{eq:incidence}
                         N(M(v)-P)=0,\qquad v\in\DD^* .
\end{equation}
When \(P\in\RR^4\), Lemma~\ref{lem:realroots} accounts for all the roots. Over a complex target there may be more than two. Fix any two roots \(z,w\), allowing \(z=w\) only at a zero of multiplicity at least two. We measure their departure from conjugate arguments by
\[
 \cB(z,w)=
 \sqrt{\frac{(1-|z|^2)(1-|w|^2)}{|zw|}}\,
 \left|\sin\frac{\arg z+\arg w}{2}\right|.
\]
The absolute value makes the expression independent of the choices of argument. It vanishes for conjugate roots. At a repeated root the planar Joukowski map reappears, since
\[
          \cB(z,z)=|\im(z+z^{-1})|
                         =|\im z|\,(|z|^{-2}-1).
\]

More generally, let \(\ell^2=zw\). Then
\[
    \cB(z,w)=|\im(\ell+\ell^{-1})|\,
           \frac{\sqrt{(1-|z|^2)(1-|w|^2)}}{1-|zw|}.
\]
The last factor is at most one, with equality precisely when the moduli coincide. In fact, the difference of the squared denominator and squared numerator is \((|z|-|w|)^2\).

\begin{theorem}[Two-root comparison]\label{thm:pair}
For every pair of roots of \eqref{eq:incidence}, counted as above,
\begin{equation}\label{eq:pair}
                         \cB(z,w)\le |\im P| .
\end{equation}
\end{theorem}

Section~\ref{sec:separated} contains the proof. We first explain why this particular comparison gives the sharp growth constant. For a real target both sides of \eqref{eq:pair} vanish. Moving the target in an imaginary direction and retaining the first-order terms gives a differential estimate on the real target space.

\subsection{Moving a real target}

\begin{corollary}\label{cor:inverse}
For \(z\in\DD^*\) with \(\im z>0\) and every \(Q\in\cS_{M(z)}\),
\[
                    m_M(z,Q)\ge |z|^{-2}-1 .
\]
At a real parameter \(x\ne0\) we have \(|M'(x)|\ge |x|^{-2}-1\).
\end{corollary}

\begin{proof}
Fix a real unit vector \(\nu\) and take \(P=Q+\ii t\nu\), \(t>0\). The two simple roots at \(t=0\) continue holomorphically. Their expansions are
\[
 \begin{aligned}
     z(t)&=z+\ii t\,D Z_Q(\nu)+O(t^2),\\
     w(t)&=\bar z+\ii t\,\overline{D Z_Q(\nu)}+O(t^2).
 \end{aligned}
\]
Both first-order terms have the same sign in front of \(\ii t\). Indeed, the branches are conjugate over real targets and their differentials extend complex linearly. Choose the arguments to sum to zero at \(t=0\). Then
\[
       \frac{\arg z(t)+\arg w(t)}{2}
           =t\,\re\frac{D Z_Q(\nu)}{z}+O(t^2).
\]
With \(r=|z|\), divide \eqref{eq:pair} by \(t\) and let \(t\downarrow0\) to obtain
\[
          \frac{1-r^2}{r}
                   \left|\re\frac{D Z_Q(\nu)}{z}\right|\le1 .
\]
The two rows of \(D Z_Q\) are orthogonal and have equal length. By \eqref{eq:inverse-diff} the largest possible absolute value in the last display is \(1/(r m_M(z,Q))\). This gives the desired estimate. Figure~\ref{fig:roots} shows the variation in a direction where that maximum is attained.

As \(z\) tends to \(x\) from above, \(\im M(z)/|\im M(z)|\) tends to \(M'(x)/|M'(x)|\). The real part of \((M(z)-Q)/|\im M(z)|\) is perpendicular to this moving unit vector. Thus \(m_M(z,Q)\to |M'(x)|\), uniformly in the choice of \(Q\) on the sphere.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[diagram]
 \begin{scope}
    \fill[sea!5] (0,0) ellipse[x radius=2.23,y radius=.95];
    \draw[maincurve] (0,0) ellipse[x radius=2.23,y radius=.95];
    \draw[guide] (0,-1.5)--(0,0);
    \draw[axis] (0,0)--(0,1.95) node[above] {\(B\)};
    \draw[sea,line width=.95pt,-{Stealth[length=5pt]}]
            (0,0)--(1.793,-.565) node[midway,below=3pt] {\(IB\)};
    \fill[ink] (0,0) circle (1.7pt) node[left=3pt] {\(A\)};
    \fill[ember] (1.793,-.565) circle (2.0pt)
                      node[right=3pt,below=3pt] {\(Q\)};
    \node[sea] at (-1.65,1.14) {\(\cS_{M(z)}\)};
    \node[dlabel] at (0,-2.56) {A section of the image sphere};
 \end{scope}
 \begin{scope}[shift={(7.05,0)}]
    \draw[slate,line width=.5pt] (0,0) circle (2.06);
    \draw[axis] (-2.22,0)--(2.39,0) node[right] {\(\re v\)};
    \draw[axis] (0,-2.16)--(0,2.22);
    \draw[guide] (0,0) circle (1.39);
    \foreach \a in {40,-40}{
      \draw[sea,line width=.65pt] (0,0)--(\a:1.39);
      \draw[ember!80,thin,dashed] (0,0)--({\a+21}:1.39);
      \fill[sea] (\a:1.39) circle (1.85pt);
      \draw[ember,line width=.95pt,-{Stealth[length=4.7pt]}]
        (\a:1.39) arc[start angle=\a,delta angle=20,radius=1.39];
      \draw[ember,fill=white,line width=.8pt] ({\a+21}:1.39) circle (1.8pt);
    }
    \node[sea,right=1pt] at (40:1.39) {\(z\)};
    \node[sea,below right=0pt] at (-40:1.39) {\(\bar z\)};
    \node[ember,above=2pt,fill=white,inner sep=1pt] at (61:1.39) {\(z(t)\)};
    \draw[ember,line width=.5pt] (-19:1.47)--(2.13,-.83)
        node[right=1pt,inner sep=1pt,ember] {\(w(t)\)};
    \node[dlabel] at (0,-2.56) {The two roots over \(Q+\ii t\nu\)};
 \end{scope}
\end{tikzpicture}
\figcap{At \(Q\) the roots are conjugate. Choose \(\nu\) so that \(D Z_Q(\nu)\) is a positive multiple of \(z\). Under an imaginary displacement of the target both arguments then increase at the same rate, with no first-order change of radius.}\label{fig:roots}
\end{figure}

\subsection{A Lipschitz function on the target space}

The factor \(r^{-2}-1\) in Corollary~\ref{cor:inverse} is the negative derivative of \(r+r^{-1}\). This suggests a choice of radial coordinate in which the inverse has a simple metric bound.

Let \(M\) be centered and let \(\Omega\) be the image of its associated function. For \(Q\in\Omega\) denote the modulus of the unique quaternionic preimage by \(r(Q)\). Set
\[
 U(Q)=
 \begin{cases}
    r(Q)+r(Q)^{-1},& Q\in\Omega,\\
    2,&Q\notin\Omega .
 \end{cases}
\]

\begin{proposition}\label{prop:lip}
The function \(U\) is \(1\)-Lipschitz on \(\RR^4\), and
\begin{equation}\label{eq:Ubound}
                  U(Q)\ge |Q|,\qquad
                  \bstar{M(z)}\le |z|+|z|^{-1}.
\end{equation}
In particular every point omitted by \(M\) has modulus at most two.
\end{proposition}

\begin{proof}
At a nonreal parameter \(z\) we have \(r=|Z|\). It follows from \eqref{eq:inverse-diff} that \(|\nabla r|=1/m_M(z,Q)\). At a real parameter \(x\) the corresponding length is \(1/|M'(x)|\). The chain rule and Corollary~\ref{cor:inverse} therefore give \(|\nabla U|\le1\) on \(\Omega\).

\proofstep{Extension across the omitted set} At a finite boundary point of \(\Omega\) the inverse radius tends to one. Otherwise a subsequence of preimages would stay in a smaller ball, away from the pole, and have an interior limit mapping to the boundary point. Thus \(U\) is continuous. On a segment contained in \(\Omega\) we integrate the gradient bound. If the segment meets the complement, integrate from each endpoint up to the first point of the complement. Both stopping values are two, and the lengths traversed add up to at most the length of the segment.

\proofstep{Comparison along a ray} The image contains a neighborhood of infinity. Indeed, \(M^{-1}(z)=ze+O(z^3)\) near \(0\), so its associated function is locally invertible there. Invert the punctured image by \eqref{eq:inversion}. Since \(M\) is centered, \(M[q]=q^{-1}+O(|q|)\), giving \(U(Q)=|Q|+O(|Q|^{-1})\) as \(|Q|\to\infty\). For a unit vector \(u\) and \(0\le t<T\), the Lipschitz estimate gives
\[
                 U(tu)\ge U(Tu)-(T-t).
\]
Let \(T\to\infty\) to get \(U(tu)\ge t\). All the points on \(\cS_{M(z)}\) have inverse radius \(|z|\), which gives the second inequality of \eqref{eq:Ubound}.
\end{proof}

\subsection{Growth, covering and the first coefficients}

Apply Proposition~\ref{prop:lip} to the centered reciprocal \eqref{eq:centered}. The Bieberbach estimate for \(n=2\) follows at once. The point \(p=a_2\) is omitted, so \(|a_2|\le2\).

For \(q\ne0\) put \(Q=p+f(q)^{-1}\) and \(r=|q|\). The preimage radius of \(Q\) is \(r\). To get the upper growth bound, compare \(U(Q)\) with \(U(p)\). For the lower bound, compare \(U(Q)\) with \(|Q|\). This gives
\[
 \begin{aligned}
      \frac{(1-r)^2}{r}&=U(Q)-U(p)\le |Q-p|,\\
      |Q-p|&\le |Q|+|p|\le r+r^{-1}+|a_2|.
 \end{aligned}
\]
Since \(|Q-p|=1/|f(q)|\), these two lines prove \eqref{eq:growth}. They also give the slightly stronger lower bound \(r/(1+|a_2|r+r^2)\). Each finite boundary point of \(f(\BB)\) is a limit of \(f(q_j)\) with \(|q_j|\to1\), so its modulus is at least \((2+|a_2|)^{-1}\ge1/4\). The image is open and contains \(0\). This proves the covering assertion. In particular, a boundary point of modulus \(1/4\) forces \(|a_2|=2\).

For sharpness let \(|u|=1\). The stem of \(K_u\) is \(z(1-zu)^{-2}\), with inverse \(e/z-2u+zu^2\). This is a Joukowski stem, so its associated function is injective. The inverse stem has quadratic norm \(z^{-2}(1-2(e\cdot u)z+z^2)^2\), which has no zero in \(\DD^*\). Equation~\eqref{eq:inversion} therefore gives \(K_u\in\sh\). At \(q=ru^c\) and \(q=-ru^c\) we have equality in the upper and lower bounds, respectively. Also \(a_2=2u\) and \(a_3=3u^2\). The point \(-u^c/4\) is a boundary limit at \(-u^c\). It cannot belong to the image, by continuity of the inverse there. Thus the covering radius is sharp as well.

\subsection{Distortion on the real diameter}\label{sec:distortion}

At a real base point we can use the classical Koebe transform. The reason is that the disk automorphism \(v\mapsto(t+v)/(1+tv)\), with \(-1<t<1\), has real coefficients. It acts on every slice and maps \(\BB\) bijectively onto itself. Compose \(F\) with this map, subtract \(F(t)\), then multiply on the right by \(((1-t^2)F'(t))^{-1}\). The last factor exists by Lemma~\ref{lem:realroots}. The resulting stem represents a function \(f_t\in\sh\).

\proofstep{Derivative bounds} The second coefficient of \(f_t\) is
\[
         \tfrac12(1-t^2)F''(t)F'(t)^{-1}-t ,
\]
so its modulus is at most two. Taking the quaternionic real part and using \(\frac{\dd}{\dd t}\log|F'(t)|=\qre\big(F''(t)F'(t)^{-1}\big)\) gives
\[
   \left|\frac{\dd}{\dd t}\log|F'(t)|-\frac{2t}{1-t^2}\right|
            \le\frac4{1-t^2}.
\]
Integration from \(0\) gives \eqref{eq:distortion} for \(t>0\). For \(t<0\) use \(-f(-q)\). The functions \(K_1\) and \(K_{-1}\) have derivatives \((1+t)/(1-t)^3\) and \((1-t)/(1+t)^3\), so both bounds are sharp. If equality holds at some \(t\ne0\), it holds in the differential inequality at all points between \(0\) and \(t\). At \(0\) this gives \(\qre a_2=\pm2\), hence \(a_2=\pm2\). The equality case of Theorem~\ref{thm:growth}, proved in Section~\ref{sec:strict}, then gives \(f=K_{\pm1}\).

\proofstep{The logarithmic derivative} The automorphism sends \(-t\) to \(0\). Since \(F(0)=0\), we have \(f_t(-t)=-F(t)F'(t)^{-1}/(1-t^2)\). For \(0<t<1\), applying \eqref{eq:growth} to \(f_t\) at this single point gives
\[
   \frac{t}{(1+t)^2}\le\frac{|F(t)|}{(1-t^2)|F'(t)|}
                   \le\frac{t}{(1-t)^2},
\]
which is equivalent to \eqref{eq:logder}. The upper and lower bounds are attained by \(K_1\) and \(K_{-1}\), respectively. For \(t<0\) apply the same argument to \(-f(-q)\).

The upper bound has a useful consequence for \(0<t<1\). We have
\[
   \frac{\dd}{\dd t}\log|F(t)|\le\frac{|F'(t)|}{|F(t)|}
      \le\frac{1+t}{t(1-t)}=\frac{\dd}{\dd t}\log\frac{t}{(1-t)^2} .
\]
Thus \((1-t)^2|f(t)|/t\) is nonincreasing, and so is \((1-t)^2|f(-t)|/t\). This proves Theorem~\ref{thm:uniform}\textup{(ii)} subject to the equality case of Theorem~\ref{thm:growth}. We will use the monotonicity again in Section~\ref{sec:real} to take a limit along each real radius.

\section{The maximum principle for two roots}\label{sec:separated}

We return to Theorem~\ref{thm:pair}. The complex Hessian of \(\cB\) need not be positive semidefinite. At a local maximum, however, the Laplacian along \emph{every} holomorphic curve must be nonpositive. To exclude a maximum we only need to find one curve on which the Laplacian is positive. For distinct roots the two root equations select a complex line in the target space. At a multiple root we construct a curve along which the root remains multiple.

Throughout this section \(M\) is an exterior stem. We call \(z,w\) an \emph{admissible pair over \(P\)} if both solve \eqref{eq:incidence}, with \(z=w\) allowed only at a multiple root.

\subsection{The second derivative in logarithmic coordinates}

The sum of the arguments already occurs in \(\cB\). To separate it from the ratio of the moduli, choose local logarithms near a pair with \(\cB>0\) so that
\[
   T=\tfrac12(\log z+\log w)=-x+\ii\phi,\qquad
   V=\tfrac12(\log z-\log w)=-y+\ii t,\qquad 0<\phi<\pi.
\]
Then \(\mathrm e^{-x}=\sqrt{|zw|}\) and \(\mathrm e^{-2y}=|z|/|w|\). In particular \(x>|y|\), and
\[
      \cB=2h\sin\phi,\qquad
      h=\sqrt{\sinh(x+y)\sinh(x-y)}
       =\sqrt{\sinh^2 x-\sinh^2 y}.
\]
Subscripts \(T,V\) denote Wirtinger derivatives. The Levi form \(\cL_{\cB}(D)=\sum_{j,k}\cB_{j\bar k}D_j\overline{D_k}\) at \(D\in\CC^2\) is one quarter of the Laplacian of \(\cB\) along a holomorphic curve with velocity \(D\) in the \(T,V\) coordinates. We compute it in the direction that the root equations will select at a critical point.

\begin{lemma}\label{lem:levi}
We have
\[
         \cL_{\cB}(\cB_T,-\cB_V)=\tfrac12 h h_y^2\sin\phi .
\]
In particular the expression is nonnegative.
\end{lemma}

\begin{proof}
Since \(\partial_T=-(\partial_x+\ii\partial_\phi)/2\) and \(\cB\) is independent of \(t\), sixteen times the left-hand side equals
\[
 (\cB_{xx}+\cB_{\phi\phi})(\cB_x^2+\cB_\phi^2)+\cB_{yy}\cB_y^2
       -2(\cB_{xy}\cB_x-\cB_{\phi y}\cB_\phi)\cB_y .
\]
Substitute \(\cB=2h\sin\phi\) and divide by \(8\sin\phi\). The result is
\begin{align*}
   &\sin^2\phi\,\big((h_{xx}-h)h_x^2+h_{yy}h_y^2-2h_xh_yh_{xy}\big)\\
   &\hspace{18mm}+\cos^2\phi\,\big((h_{xx}-h)h^2+2h h_y^2\big).
\end{align*}
Differentiation of \(h^2=\sinh^2 x-\sinh^2 y\) gives
\begin{align*}
  h_x^2-h_y^2&=1+\sinh^2x+\sinh^2y,& h_{xx}-h&=-h_y^2/h,\\
  h_{yy}&=-(\cosh(2y)+h_y^2)/h,& h_{xy}&=-h_xh_y/h .
\end{align*}
The first parenthesis reduces to \((h_y^2/h)(h_x^2-h_y^2-\cosh(2y))=h h_y^2\). The second gives the same value. Combining the sine and cosine terms proves the formula.
\end{proof}

\subsection{The direction selected at a maximum}

Write \(b(P)=|\im P|\), the distance to the real target space. We compose \(\cB\) with a strictly convex function so that the second derivative test remains decisive even when \(|z|=|w|\).

\begin{lemma}\label{lem:nomax}
Let \(\sigma>0\) and let \(\Phi\) be a smooth function on \((0,\infty)\) with \(\Phi'>0\) and \(\Phi''>0\). The function
\[
                \mathcal A=\Phi(\cB(z,w))-\sigma b(P)
\]
on the set of admissible pairs has no local maximum at a point with \(\cB>0\) and \(b(P)>0\).
\end{lemma}

\begin{proof}
Suppose such a maximum occurs and put \(\nu=\im P/b(P)\). This real unit vector is normal to the level surface of \(b\) in the imaginary coordinates. On the line \(P+\zeta\nu\) the function \(b\) is harmonic near \(\zeta=0\). We will use this line when the roots are distinct.

\proofstep{Distinct roots} Let \(z\ne w\), and set \(D_z=M(z)-P\) and \(D_w=M(w)-P\). Both vectors are null, and
\[
          -2D_z\cdot D_w=N(M(z)-M(w))\ne0.
\]
In particular \(D_z\) and \(D_w\) are linearly independent. The two equations therefore have independent differentials in \(P\), and their common zero set in \((P,z,w)\) is a smooth complex manifold near the point.

If \(z\) were a multiple root, the vector \((\dot P,\dot z,\dot w)=(0,1,0)\) would be tangent to that manifold. At a maximum we would have \(\partial_z\cB=0\). This is impossible, since the radial derivative of \(\sqrt{(1-|z|^2)/|z|}\) is strictly negative. The same argument applies to \(w\), so the two roots are local holomorphic functions of \(P\).

For holomorphic functions of \(P\) we take the complex gradient \(\nabla H=(\partial H/\partial P_j)_{j=0}^3\) with the bilinear dot product. Implicit differentiation gives
\[
       \nabla\log z=\frac{D_z}{z\, D_z\cdot M'(z)},\qquad
       \nabla\log w=\frac{D_w}{w\, D_w\cdot M'(w)} .
\]
Both gradients are null and their dot product is nonzero. Passing to the half-sum and half-difference diagonalizes their Gram matrix,
\[
     \nabla T\cdot\nabla V=0,\qquad
     N(\nabla T)=-N(\nabla V)=\lambda\ne0.
\]
At the maximum the first derivative condition is
\[
   \cB_T\nabla T+\cB_V\nabla V=c\nu,\qquad
              c=\frac{-\ii\sigma}{2\Phi'(\cB)}.
\]

Take the dot product of this identity first with \(\nabla T\) and then with \(\nabla V\). Along \(P+\zeta\nu\) this gives
\[
      (T'(0),V'(0))=\frac{\lambda}{c}(\cB_T,-\cB_V).
\]
Thus the direction in Lemma~\ref{lem:levi} is forced by the two null gradients. Moreover, \(\partial_\zeta\cB(0)=c\), since \(\nu\cdot\nu=1\). As \(b(P+\zeta\nu)=b(P)+\im\zeta\) near zero, the chain rule gives
\[
   \partial_\zeta\partial_{\bar\zeta}\mathcal A(0)
     =\Phi''(\cB)|c|^2+
       \Phi'(\cB)\left|\frac{\lambda}{c}\right|^2
                        \tfrac12 h h_y^2\sin\phi>0 ,
\]
which is impossible at a maximum.

\proofstep{A fixed multiple root} The preceding implicit differentiation is unavailable at a multiple root. Let \(z=w=z_0\) and put \(X=M(z_0)-P\), \(m=M'(z_0)\). We have
\[
           N(X)=0,\qquad X\cdot m=0,\qquad N(m)\ne0 .
\]
First keep \(z_0\) fixed. All targets \(M(z_0)-X'\) with \(N(X')=0\) and \(X'\cdot m=0\) retain this multiple root. The term \(\Phi(\cB(z_0,z_0))\) is constant, so \(b\) has a local minimum among these targets at \(X'=X\). If \(X\ne0\), then \(X\) and \(m\) are independent. The constraints define a complex manifold. Differentiating along a tangent vector and its multiple by \(\ii\) shows that \(\nu\) is orthogonal to the tangent space for the bilinear product. Consequently
\[
            \nu=\alpha X+\gamma m\qquad\text{for some }\alpha,\gamma\in\CC .
\]
At \(X=0\) use the lines \(X'=\zeta n\) with \(n\) null and \(n\cdot m=0\). Such vectors span \(m^\perp\). Indeed, \(N(m)\ne0\) makes the bilinear form on \(m^\perp\) nondegenerate. Choose a basis \(b_1,b_2,b_3\) orthonormal for this form. The vectors \(b_j\pm\ii b_k\), \(j\ne k\), are null and span \(m^\perp\). Thus the same representation holds with \(\alpha=0\). In both cases \(1=N(\nu)=\gamma^2N(m)\), so \(\gamma\ne0\).

\proofstep{Moving the multiple root} We need a holomorphic curve of targets whose velocity at the contact point is a complex multiple of \(\nu\). To preserve the two constraints as \(z\) moves, choose a local square root and put \(S=M'/\sqrt{N(M')}\), \(S_0=S(z_0)\). Then \(N(S)=1\) and \(S_0\cdot X=0\). For \(z\) near \(z_0\) set
\[
     X_0(z)=X-\frac{X\cdot S(z)}{1+S_0\cdot S(z)}\,(S_0+S(z)).
\]
Since \(N(S_0+S)=2(1+S_0\cdot S)\), substitution gives \(N(X_0(z))=0\) and \(X_0(z)\cdot S(z)=0\). Its derivative at \(z_0\) is \(-(X\cdot S'(z_0))S_0\). Multiplication by a scalar preserves both constraints, so for every \(\tau\in\CC\) the target
\[
     P_\tau(z)=M(z)-\big(1+\tau(z-z_0)\big)X_0(z)
\]
has a multiple root at \(z\), and
\[
     P_\tau(z_0)=P,\qquad P_\tau'(z_0)=\beta m-\tau X,
\]
where \(\beta\in\CC\) does not depend on \(\tau\).

On these curves \(\cB(z,z)=|\im(z+z^{-1})|\) is harmonic near \(z_0\), because it is positive there. Its differential is nonzero since \(1-z_0^{-2}\ne0\). If \(\beta=0\), take \(\tau=0\). Then \(b(P_0(z))\) has zero differential at \(z_0\) and \(\mathcal A\) has a nonzero one, which excludes a maximum.

If \(\beta\ne0\), take \(\tau=-\beta\alpha/\gamma\). The representation of \(\nu\) gives \(P_\tau'(z_0)=(\beta/\gamma)\nu\). Write \(Y=\im P_\tau\) and \(b=|Y|\) along the curve. Then
\[
       \Delta b=\frac{|\nabla Y|^2-|\nabla b|^2}{b}=0
                       \quad\text{at }z_0,
\]
since \(Y\) is harmonic and its two partial derivatives at \(z_0\) are parallel to \(\nu=Y/b\). The chain rule now gives
\[
   \partial_z\partial_{\bar z}\mathcal A(z_0)
        =\Phi''(\cB)\,|\partial_z\cB|^2>0 ,
\]
which again excludes a maximum.
\end{proof}

\subsection{Control at infinity and completion of the comparison}

It remains to rule out escape to the boundary of the parameter disk or to infinity in the target. The second possibility requires a finer estimate when the target becomes nearly real, since \(b(P)\) may stay small while \(|P|\) tends to infinity.

\begin{proof}[Proof of Theorem~\ref{thm:pair}]
First suppose that \(M\) extends holomorphically across the unit circle. By a real translation we may take \(c_0=0\). Choose
\[
    \Phi(s)=s-\delta(1-\mathrm e^{-s}),\qquad
    \sigma=1+\epsilon,\qquad 0<\delta<1,\quad \epsilon>0,
\]
and let \(\mathcal A\) be as in Lemma~\ref{lem:nomax}. Thus \(\Phi(0)=0\), \(0<\Phi'\le1\) and \(\Phi''>0\). It remains to show that any positive supremum of \(\mathcal A\) is attained in the interior.

\proofstep{Bounded targets} For bounded \(P\), the roots stay away from the pole, since \(N(vM(v)-vP)\) tends to one at \(v=0\). If one root approaches the unit circle, \(\cB\) tends to zero. The multiplicity convention is closed under interior limits. In particular, when distinct roots coalesce their limit is a multiple root.

For unbounded targets we claim that
\begin{equation}\label{eq:infty}
             \limsup_{|P|\to\infty}\mathcal A\le0
\end{equation}
along every sequence of pairs of roots. Set \(R=|P|\) and pass to a subsequence with \(P/R\to P_0\). For every root \(v\) we have \(|1/v|\le C R\) for \(R\) large. Otherwise \(vP\to0\) along a subsequence while \(vM(v)\to e\). We will use
\begin{equation}\label{eq:radical}
   \cB(z,w)\le \left|\im\sqrt{1/(zw)}\right|,\qquad
   \left|\im\sqrt{N(Y)}\right|^2
       =\tfrac12\big(|N(Y)|-\re N(Y)\big)\le|\im Y|^2.
\end{equation}
The absolute values are independent of the choice of square root.

\proofstep{A nonreal limiting direction} Suppose \(\im P_0\ne0\). If \(\cB/R\to0\) along a subsequence, then \(\mathcal A\to-\infty\) there. It therefore suffices to consider subsequences with \(\cB/R\) bounded below by a positive constant. The first estimate in \eqref{eq:radical} and the upper bound on \(|1/v|\) keep both \(1/(Rz)\) and \(1/(Rw)\) in a compact subset of \(\CC\setminus\{0\}\). On writing \(v=1/(R\lambda)\) and dividing by \(R^2\), the root equation tends locally uniformly there to \(N(e\lambda-P_0)=0\). By Rouch\'e's theorem the two limiting roots exhaust this monic quadratic, counting multiplicities. Hence
\[
         \frac{1}{R^2zw}\longrightarrow N(P_0),\qquad
         \limsup\frac{\cB}{R}\le|\im P_0|.
\]
Since \(\sigma>1\), this gives \eqref{eq:infty}.

\proofstep{A real limiting direction} Now let \(P_0\) be real, so \(N(P_0)=1\). An error of size \(o(R)\) would no longer suffice. The stem \(M\) is bounded on each closed annulus \(\epsilon_0\le|v|\le1\), so all roots tend to zero. Moreover, \(Rv\) stays bounded. Otherwise \(M(v)/R\to0\) along a subsequence and the equation divided by \(R^2\) would tend to one. Put \(s=Rv\). Centering removes the term of order \(R^{-1}\) in
\[
     L_R(s)=N\big((s/R)M(s/R)-sP/R\big)
            =N(e-sP/R)+O(R^{-2}).
\]
The error and its derivative are uniform on fixed compact sets. The limiting polynomial \(N(e-sP_0)\) has both roots on \(|s|=1\). Hence all roots lie in \(|s|<2\) for large \(R\), and there are exactly two by Rouch\'e's theorem. On \(|s|=2\) the logarithmic derivatives of \(L_R\) and \(N(e-sP/R)\) differ by \(O(R^{-2})\). Integrating their difference against \(s\) and \(s^2\) gives the same error for the first two power sums. The product of the two roots is half the difference between the square of the first power sum and the second power sum. Thus
\[
        R^2zw=N(P/R)^{-1}+O(R^{-2}).
\]
This estimate holds even when the limiting roots coincide. As \(N(P/R)\to1\), \eqref{eq:radical} now gives
\[
      \cB(z,w)\le R\left|\im\sqrt{N(P/R)}\right|+O(R^{-1})
                   \le b(P)+O(R^{-1}).
\]
This proves \eqref{eq:infty} in the remaining case.

\proofstep{Removal of the auxiliary assumptions} A positive value of \(\mathcal A\) would therefore lead to an interior positive maximum, where \(\cB>0\). For a real target the roots are conjugate or double real, and then \(\cB=0\). Thus the maximum has \(b(P)>0\) as well, contradicting Lemma~\ref{lem:nomax}. Letting \(\delta,\epsilon\) tend to zero proves the theorem under the extension assumption.

For a general exterior stem apply the result to \(M_\rho(v)=\rho M(\rho v)\), the target \(\rho P\), and the roots \(z/\rho,w/\rho\), where \(\max(|z|,|w|)<\rho<1\). The residue stays equal to \(e\). Letting \(\rho\uparrow1\) proves \eqref{eq:pair}.
\end{proof}

\section{Strict growth and the cases of equality}\label{sec:strict}

Pointwise strictness in the growth theorem would still allow \((1-r)^2 M_f(r)\) to approach one. To control this limit we need an improvement that persists as \(r\uparrow1\).

Let \(M\) be a centered exterior stem. Theorem~\ref{thm:square} gives a useful dichotomy. If \(|c_1|=1\), then \(M\) is a Joukowski stem and the omitted points can be described explicitly. If \(|c_1|<1\), we can improve the two-root comparison near the pole. The maximum principle of Section~\ref{sec:separated} then carries the improvement to the outer boundary. We treat this second case first, keeping track of the dependence on \(|c_1|\).

\subsection{Two points over one target}

\begin{lemma}\label{lem:pole}
Let \(M\) be a centered exterior stem with \(|c_1|\le k<1\), and let \(z,w\) be an admissible pair over \(P\) with \(|z|,|w|\le(1-k)/12\). Then
\begin{equation}\label{eq:pole}
   |\im P|\ge\frac12\Big(1-\frac{1+k}2|zw|\Big)
                       \left|\frac1z-\frac1{\bar w}\right| .
\end{equation}
\end{lemma}

\begin{proof}
We begin with distinct roots. The idea is to realize them as two quaternionic points whose images differ by a known multiple of the imaginary part of \(P\).

\proofstep{Choosing the points} Write \(P=Q+\ii Y\) with \(Q,Y\in\RR^4\). Since \(M(z)-P\) is null, some \(I\in\SSph\) gives a point \(q=\re z+I\im z\) with \(M[q]=Q+IY\). For the second root use its reflection. Real type makes \(M(\bar w)-\bar P\) null, so there is a \(J\in\SSph\) such that \(q'=\re w-J\im w\) satisfies \(M[q']=Q-JY\). Hence
\begin{equation}\label{eq:two-point}
                  M[q]-M[q']=(I+J)Y .
\end{equation}
Here \(I+J\ne0\). Otherwise \(q'=\re w+I\im w\) would differ from \(q\) and have the same image.

\proofstep{Estimating the pole and the regular part} Put \(s=1/z\) and \(t=1/\bar w\). Then \(q^{-1}=\re s+I\im s\) and \((q')^{-1}=\re t+J\im t\). With \(\gamma=I\cdot J\) we have \(|I+J|^2=2+2\gamma\), and expansion gives
\begin{align*}
 |q^{-1}-(q')^{-1}|^2-\tfrac14|I+J|^2|s-t|^2
    &=\frac{1-\gamma}2\big((\re s-\re t)^2+(\im s+\im t)^2\big)\ge0 .
\end{align*}
For the regular part, set \(r_0=(1-k)/12\). By Theorem~\ref{thm:square} each \(|c_j|\le1\). In the telescoping sum for \(q^j-(q')^j\) every term contains \(q-q'\) between powers of \(q\) and \(q'\). Its norm is therefore at most \(r_0^{j-1}|q-q'|\). Summing gives \(|q^j-(q')^j|\le j r_0^{j-1}|q-q'|\). Use \(|q-q'|=|q||q'||q^{-1}-(q')^{-1}|\) and keep the coefficient \(c_1\) separate. Since \(\sum_{j\ge2}j r_0^{j-1}=(1-r_0)^{-2}-1\le6r_0\), we obtain
\[
  |M[q]-M[q']|\ge\big(1-|zw|(k+6r_0)\big)\,|q^{-1}-(q')^{-1}|
     \ge\tfrac12|I+J|\Big(1-\frac{1+k}2|zw|\Big)|s-t| .
\]
Together with \eqref{eq:two-point} this is \eqref{eq:pole}.

\proofstep{Coalescing roots} Suppose \(z=w\). For a fixed parameter \(v\), targets \(P'\) giving a multiple root satisfy \(N(M(v)-P')=0\) and \((M(v)-P')\cdot M'(v)=0\). As \(N(M'(v))\ne0\), this is a two-dimensional complex cone in a three-dimensional affine space. Allowing \(v\) to vary adds one complex parameter. The projection of these pairs \((v,P')\) onto target space has measure zero in \(\CC^4\). Indeed, away from the vertices one can cover the pairs by countably many smooth charts of real dimension six, and the vertices project onto the curve \(P'=M(v)\).

Choose \(P_j\to P\) outside this projection. By Rouch\'e's theorem there are two distinct roots tending to \(z\). Apply the preceding estimate and pass to the limit. If \(|z|=r_0\), use a slightly larger radius in the estimate for the regular part and then decrease it to \(r_0\).
\end{proof}

Since \((1-|z|^2)(1-|w|^2)\le(1-|zw|)^2\) and \(|zw|-\re(zw)\le\frac12|\bar w-z|^2\), the definition of \(\cB\) gives
\begin{equation}\label{eq:Bupper}
   \cB(z,w)\le\tfrac12(1-|zw|)\left|\frac1z-\frac1{\bar w}\right|,\qquad
   \cB(z,w)\le|zw|^{-1/2}.
\end{equation}
Compare the first factor \(1-|zw|\) with the corresponding factor in \eqref{eq:pole}. The difference is \(\tfrac12(1-k)|zw|\). To retain a fixed fraction of this gain, take \(0\le k<1\) and set
\[
    \varepsilon_k=\frac{1-k}{432},\qquad
    \mu(k)=1+\tfrac12\varepsilon_k^2(1-k)=1+\frac{(1-k)^3}{373248},
\]
as in Corollary~\ref{cor:loss}.

\begin{lemma}\label{lem:annulus}
Let \(M\) be a centered exterior stem with \(|c_1|\le k<1\). For every admissible pair with \(|z|,|w|\ge\varepsilon_k\),
\begin{equation}\label{eq:annulus}
                 \mu(k)\,\cB(z,w)\le|\im P| .
\end{equation}
\end{lemma}

\begin{proof}
We need a boundary estimate on the inner circle before we can apply the maximum principle. There are two possibilities for the second root.

\proofstep{Both roots near the pole} Let \(|z|=\varepsilon_k\) and set \(r_0=(1-k)/12=36\varepsilon_k\). If \(\varepsilon_k\le|w|\le r_0\), then \(|zw|\ge\varepsilon_k^2\). Thus
\[
   \mu(k)(1-|zw|)\le1-|zw|+\tfrac12(1-k)|zw|=1-\frac{1+k}2|zw| .
\]
The claim follows from \eqref{eq:pole} and \eqref{eq:Bupper}.

\proofstep{The second root farther away} For \(|w|>r_0\) we use the two points in \eqref{eq:two-point}. The difference of the moduli of their images now suffices. We have \(|M[q]|\ge\varepsilon_k^{-1}-\sum_{j\ge1}\varepsilon_k^j\ge36/r_0-1\), while \eqref{eq:Ubound} gives \(|M[q']|\le|w|+|w|^{-1}\le1+1/r_0\). As \(|I+J|\le2\) and \(1/r_0\ge12\),
\[
   |\im P|\ge\frac{35}{2r_0}-1\ge\frac{12}{r_0}
          \ge\mu(k)(\varepsilon_k r_0)^{-1/2}\ge\mu(k)\cB(z,w) .
\]
We used \(\mu(k)\le2\) and \((\varepsilon_k r_0)^{-1/2}=6/r_0\).

\proofstep{Propagation through the annulus} First suppose that \(M\) extends holomorphically across the unit circle. Take \(0<\delta<1\) and use the test function
\[
   \mathcal A=\Phi\big(\mu(k)\cB(z,w)\big)-b(P),\qquad
   \Phi(s)=s-\delta(1-\mathrm e^{-s}),
\]
on admissible pairs with \(\varepsilon_k\le|z|,|w|<1\). Here \(M\) and \(\cB\) are bounded. Since the real and imaginary parts of the null vector \(M(z)-P\) have equal length, \(|P|\le C+2b(P)\). Hence \(\mathcal A\to-\infty\) as \(|P|\to\infty\). If one of the roots tends to the unit circle, \(\cB\) tends to zero. On the inner circle \(\mathcal A\le0\) by the two estimates just proved and the symmetry of \(\cB\). A positive supremum would be attained with \(\varepsilon_k<|z|,|w|<1\), \(\cB>0\) and \(b(P)>0\). Apply Lemma~\ref{lem:nomax} with \(\sigma=1\) and the strictly convex function \(s\mapsto\Phi(\mu(k)s)\). This excludes such a maximum. Letting \(\delta\downarrow0\) proves \eqref{eq:annulus}.

For a general stem use \(M_\rho(v)=\rho M(\rho v)\) as in the proof of Theorem~\ref{thm:pair}. Its first coefficient \(\rho^2c_1\) still has modulus at most \(k\), and the roots \(z/\rho,w/\rho\) lie in the annulus when \(\rho\) is sufficiently close to one. Let \(\rho\uparrow1\).
\end{proof}

The annular estimate has a multiplicative gain. Close to the pole we need an additive gain instead. We record both forms of the inverse differential estimate.
\begin{proposition}\label{prop:strict}
Let \(M\) be a centered exterior stem with \(|c_1|\le k<1\), and let \(\eta=\mu(k)-1=(1-k)^3/373248\). For \(z\in\DD^*\) with \(\im z>0\), \(r=|z|\), and \(Q\in\cS_{M(z)}\),
\[
 \begin{aligned}
 m_M(z,Q)&\ge r^{-2}-1+\eta         &&(0<r\le1/2),\\
 m_M(z,Q)&\ge (1+\eta)(r^{-2}-1)   &&(1/2\le r<1).
 \end{aligned}
\]
The same estimates hold for \(|M'(x)|\) at real parameters \(x\) with \(r=|x|\).
\end{proposition}

\begin{proof}
For \(r>\varepsilon_k\), repeat the imaginary variation of Corollary~\ref{cor:inverse} with \eqref{eq:annulus} in place of \eqref{eq:pair}. This gives \(m_M(z,Q)\ge(1+\eta)(r^{-2}-1)\). When \(r\le1/2\) we have \(r^{-2}-1\ge3\), so the first bound follows as well.

For \(r<(1-k)/12\) use \eqref{eq:pole} on the two branches of the same variation. Conjugation reverses the sign of the first-order term on the second branch. Hence
\[
   \frac1{z(t)}-\frac1{\overline{w(t)}}
          =-\frac{2\ii t\,D Z_Q(\nu)}{z^2}+O(t^2),
\]
so that \((1-\frac{1+k}2r^2)|D Z_Q(\nu)|\le r^2\) for every real unit vector \(\nu\). The maximum of the left-hand side over \(\nu\) is attained with \(|D Z_Q(\nu)|=1/m_M(z,Q)\). Therefore
\[
      m_M(z,Q)\ge r^{-2}-\frac{1+k}2=r^{-2}-1+\frac{1-k}2
               \ge r^{-2}-1+\eta .
\]
The two ranges of \(r\) overlap. At real parameters take limits as in Corollary~\ref{cor:inverse}.
\end{proof}

\subsection{The boundary of the omitted set}

It remains to understand the case \(|c_1|=1\). In the plane the map \(z\mapsto z^{-1}+z\) omits the segment \([-2,2]\). Its points can be written as \(\mathrm e^{\ii t}+\mathrm e^{-\ii t}\). For a quaternionic Joukowski stem we again look for a sum of two units. Their ordered product is prescribed by the stem.

\begin{proposition}\label{prop:family}
Let \(|c|=1\) and \(p\in\HH\). The Joukowski stem \(e/z+zc\) omits \(p\) if and only if there are unit quaternions \(u_1,u_2\) with
\[
                      u_1+u_2=p,\qquad u_1u_2=c .
\]
In that case \((e/z-p+zc)^{-1}\) is the stem of the function in \(\sh\) with the coefficients \eqref{eq:family}, and \(a_2=u_1+u_2\), \(a_2^2-a_3=u_1u_2\).
\end{proposition}

\begin{proof}
Put \(D(z)=1-zp+z^2c\). The stem omits \(p\) precisely when \(N(D)\) has no zero in \(\DD\). If \(p=u_1+u_2\) and \(c=u_1u_2\), then \(D(z)=(1-zu_1)(1-zu_2)\). Both factors have nonvanishing quadratic norm in \(\DD\), and so does \(D\).

Conversely, suppose \(N(D)\) has no root in \(\DD\). It is a monic polynomial of degree four with constant term one, so all its roots have modulus one. At such a root \(x+\ii y\), write \(D(x+\ii y)=X+\ii Y\). Nullity allows a choice of \(I\in\SSph\) with \(X+IY=0\). Thus \(q=x+Iy\) satisfies \(1-qp+q^2c=0\). Put \(u_1=q^{-1}\) and \(u_2=p-u_1\). Multiplying on the left by \(q^{-1}\) gives \(qc=p-q^{-1}=u_2\). Hence \(u_1u_2=c\) and \(|u_1|=|u_2|=1\).

Taking the inverse reverses the order of the two factors. Thus
\[
   F(z)=z(1-zu_2)^{-1}(1-zu_1)^{-1}
       =\sum_{n\ge1}z^n\sum_{j=0}^{n-1}u_2^j u_1^{\,n-1-j}.
\]
By \eqref{eq:inversion} and the injectivity of Joukowski stems it is the stem of a member of \(\sh\). The last two identities follow by comparison with \eqref{eq:centered}.
\end{proof}

\begin{proposition}\label{prop:contact}
If a centered exterior stem \(M\) omits \(2u\), where \(|u|=1\), then
\[
                       M(z)=e/z+z u^2 .
\]
\end{proposition}

\begin{proof}
Suppose \(|c_1|<1\) and put \(k=|c_1|\). On the region \(2<U<5/2\) the preimage radius is greater than \(1/2\). Proposition~\ref{prop:strict} and \(-\frac{\dd}{\dd r}(r+r^{-1})=r^{-2}-1\) therefore give \(|\nabla U|\le1/\mu(k)\). We only need this estimate in that range. Truncate \(U-2\) at \(1/2\) and integrate along line segments to obtain
\begin{equation}\label{eq:truncated}
         \mu(k)\min\{U-2,\,1/2\}\quad\text{is \(1\)-Lipschitz on }\RR^4 .
\end{equation}
Indeed, the truncated function is absolutely continuous on each segment. On the two level sets where it is constant its derivative vanishes almost everywhere. Since \(U(2u)=2\) and \(U(tu)\ge t\) by \eqref{eq:Ubound}, the segment from \(2u\) to \(5u/2\) gives \(\mu(k)/2\le1/2\), a contradiction.

Thus \(|c_1|=1\), and \(M(z)=e/z+zc_1\) by Theorem~\ref{thm:square}. Proposition~\ref{prop:family} gives unit quaternions with \(u_1+u_2=2u\) and \(u_1u_2=c_1\). Therefore \(u_1=u_2=u\) and \(c_1=u^2\).
\end{proof}

\subsection{Equality and the loss in the growth theorem}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:growth}]
For the centered stem \(M=F^{-1}+a_2\) we have \(|c_1|=|a_3-a_2^2|\). We start with equality in this estimate because it identifies the family in which the other equality cases must lie.

\proofstep{The Zalcman inequality} If \(|c_1|=1\), then \(M\) is a Joukowski stem by Theorem~\ref{thm:square}. It omits \(a_2\), so Proposition~\ref{prop:family} gives \eqref{eq:family} and also its converse.

\proofstep{The second coefficient and the lower growth bound} If \(|a_2|=2\), the stem \(M\) omits \(2u=a_2\). By Proposition~\ref{prop:contact},
\[
              F^{-1}=e/z-2u+zu^2=z^{-1}(1-zu)^2 .
\]
This is equivalent to \(f=K_u\). Equality in the lower estimate of \eqref{eq:growth} at a nonzero point also forces \(|a_2|=2\), by the stronger lower bound in Section~\ref{sec:radial}.

\proofstep{The upper growth bound} Suppose equality holds at a point \(q\ne0\). For \(Q=a_2+f(q)^{-1}\) we then have \(U(Q)-2=|Q-a_2|\) and \(U(a_2)=2\). If \(|c_1|<1\), Proposition~\ref{prop:strict} gives \(|\nabla U|<1\) in \(\Omega\). The last part of the segment from \(a_2\) to \(Q\) lies in \(\Omega\), so integration gives the strict inequality \(U(Q)-2<|Q-a_2|\).

It follows that \(|c_1|=1\), and we can use \eqref{eq:family}. The terms with indices \(j\) and \(j+1\) add to \(u_2^j(u_1+u_2)u_1^{n-2-j}\), whose modulus is \(|a_2|\). Pairing successive terms leaves one unit term when \(n\) is odd. We conclude that
\begin{equation}\label{eq:pairing}
            |a_n|\le\lfloor n/2\rfloor |a_2|
                        +n-2\lfloor n/2\rfloor\le n .
\end{equation}
If \(|a_2|<2\), then \(|f(q)|\le\sum|q|^n|a_n|<\sum n|q|^n\), again a contradiction. Thus \(|a_2|=2\). The converse assertions were proved in Section~\ref{sec:radial}.
\end{proof}

So far we have used no information about the existence of the limits in Theorem~\ref{thm:hayman}. Already at the level of the upper limit, the two cases \(|c_1|<1\) and \(|c_1|=1\) determine how close the growth can be to that of a Koebe function.

\begin{corollary}\label{cor:limsup}
Let \(f\in\sh\), \(\kappa=|a_3-a_2^2|\) and \(S_*=\limsup_{r\uparrow1}(1-r)^2M_f(r)\). If \(\kappa<1\), then \(f\) satisfies the first estimate in \eqref{eq:loss}, and \(S_*\le1/\mu(\kappa)\). If \(\kappa=1\), then \eqref{eq:pairing} holds and \(S_*\le|a_2|/2\). In particular, \(S_*=1\) if and only if \(f=K_u\) for some unit quaternion \(u\).
\end{corollary}

\begin{proof}
Let \(\kappa<1\) and compare the values of the function in \eqref{eq:truncated}, with \(k=\kappa\), at \(a_2\) and \(a_2+f(q)^{-1}\). For \(1/2\le r=|q|<1\) we have \(U-2=(1-r)^2/r\le1/2\) at the second point. This gives
\[
                \mu(\kappa)\frac{(1-r)^2}{r}\le\frac1{|f(q)|},
\]
as claimed. For \(\kappa=1\), \eqref{eq:pairing} bounds \(|a_n|\) by \(n|a_2|/2+1\). Summing against \(r^n\) and multiplying by \((1-r)^2\) gives \(S_*\le |a_2|/2\). Thus \(S_*=1\) forces \(|a_2|=2\), and hence \(f=K_u\) by Theorem~\ref{thm:growth}. Each \(K_u\) has \(S_*=1\).
\end{proof}

\section{Rescaling at the real endpoints}\label{sec:real}

We now turn from a bound on the upper limit to the existence of the two limits in \eqref{eq:index}. Recall the notation \(S_*\) from Corollary~\ref{cor:limsup} and put
\[
     S_*=\limsup_{h\downarrow0} h^2 M_f(1-h),\qquad
     \Pi=\{w\in\CC:\re w>0\},\qquad
     \DD_+=\{z\in\DD:\im z>0\}.
\]
The scale is suggested by the planar Koebe function. For \(\zeta\in\Pi\) we have \(\delta^2K(1-\delta\zeta)=(1-\delta\zeta)/\zeta^2\). Our first task when \(S_*>0\) is to find a fixed point \(\xi\in\partial\DD\) at which the rescaled stem has a nonzero limit of the form \(A/\zeta^2\). At the two real endpoints the monotonicity proved in Section~\ref{sec:distortion} gives a radial limit directly. A nonreal point requires a separate argument, since the parameter \(\bar\xi\) must then be considered as well.

We will use two estimates on each image sphere, one for its farthest point and one for its nearest point,
\begin{equation}\label{eq:two-bounds}
   \bstar{F(z)}\le \frac{|z|}{(1-|z|)^2},\qquad
   \sigma_-(F(z))\le
       \frac{|z|^2}{(\im z)(1-|z|^2)}\quad(z\in\DD_+).
\end{equation}
The first is the growth theorem. For the second, apply Theorem~\ref{thm:pair} to the exterior stem \(F^{-1}\) and the target \(P=F(z)^{-1}\). The root at \(z\) has multiplicity at least two because both the quadratic form and its first derivative vanish there. Inversion of the sphere now gives
\[
  1/\sigma_-(F(z))=\bstar{F(z)^{-1}}
    \ge|\im(F(z)^{-1})|\ge\cB(z,z)=(\im z)(|z|^{-2}-1).
\]
Thus away from the real axis the nearest point has modulus \(O((1-|z|)^{-1})\), even on an arc where the farthest point has modulus comparable to \((1-|z|)^{-2}\). We will use this difference in Section~\ref{sec:nonreal}.

\begin{lemma}\label{lem:real}
For each \(\xi\in\{1,-1\}\) the limit
\[
     d_\xi=\lim_{\delta\downarrow0}\delta^2|F(\xi(1-\delta))|\in[0,1]
\]
exists. Every sequence \(\delta_j\downarrow0\) has a subsequence for which
\[
  \delta_j^2 F\big(\xi(1-\delta_j\zeta)\big)\longrightarrow A/\zeta^2
     \quad\text{locally uniformly on }\Pi,\qquad
        A\in\RR^4,\quad |A|=d_\xi .
\]
\end{lemma}

\begin{proof}
It suffices to consider \(\xi=1\), since \(-F(-z)\) is again normalized. Theorem~\ref{thm:uniform}\textup{(ii)} shows that \(\delta^2|F(1-\delta)|/(1-\delta)\) is nondecreasing in \(\delta\). The growth theorem bounds it by one, so \(d_1\) exists and belongs to \([0,1]\). Write \(d=d_1\) in this proof.

Put \(G_j(\zeta)=\delta_j^2F(1-\delta_j\zeta)\). On a compact subset of \(\Pi\) we have \(1-|1-\delta_j\zeta|\ge\frac12\delta_j\re\zeta\) for large \(j\), and \eqref{eq:two-bounds} bounds \(G_j\) there. Thus a subsequence converges locally uniformly to a holomorphic map \(G\), which is real on the positive axis. For \(x>0\),
\[
         |G(x)|=\lim_{j\to\infty}\delta_j^2|F(1-\delta_jx)|=\frac d{x^2}.
\]
If \(d=0\), the identity theorem gives \(G=0\). When \(d>0\) we know the length of \(G(x)\), but its direction could in principle vary with \(x\). To rule this out, use the upper estimate in \eqref{eq:logder} at \(t=1-\delta_jx\) and pass to the limit. This gives
\[
         |G'(x)|\le\frac2x|G(x)|=\frac{2d}{x^3}.
\]
Differentiating \(G(x)\cdot G(x)=d^2x^{-4}\) gives \(G(x)\cdot G'(x)=-2d^2x^{-5}\). Thus the radial component of \(G'(x)\) already has length \(2d/x^3\). Equality holds in the Cauchy--Schwarz inequality and \(G'(x)=-2G(x)/x\). Consequently \(x^2G(x)\) is a constant real vector \(A\) of length \(d\). The identity theorem gives \(G(\zeta)=A/\zeta^2\).
\end{proof}

The length of \(A\) is independent of the subsequence. In particular, if it is zero, the rescaled stem tends to zero on compact subsets of the half-plane. A maximizing point could still approach the endpoint tangentially and escape every such compact set. The next estimate excludes this possibility.

\begin{lemma}\label{lem:tangent}
Let \(z=(t+\ii s)/(1+\ii ts)\) with \(\frac12\le t<1\) and \(-1<s<1\). Then
\[
      (1-|z|)^2\bstar{F(z)}\le132\,(1-t)^2|F(t)| .
\]
In particular, if \(d_\xi=0\) for \(\xi=1\) or \(-1\), then \((1-|z|)^2\bstar{F(z)}\to0\) as \(z\to\xi\), \(z\in\DD\).
\end{lemma}

\begin{proof}
Use the real disk automorphism from Section~\ref{sec:distortion}. It sends \(\ii s\) to \(z\) and \(0\) to \(t\). The growth theorem for \(f_t\) at this parameter, followed by \eqref{eq:logder}, gives
\[
   \bstar{F(z)}\le |F(t)|+(1-t^2)|F'(t)|\,\frac{|s|}{(1-|s|)^2}
      \le|F(t)|\left(1+\frac{(1+t)^2}{t}\,\frac{|s|}{(1-|s|)^2}\right),
\]
where \((1+t)^2/t\le8\). Now \(1-|z|^2=(1-t^2)(1-s^2)/(1+t^2s^2)\le(1-t^2)(1-s^2)\), and \((1-s^2)^2|s|/(1-|s|)^2\le4\). After multiplication by \((1-|z|)^2\) the bound becomes \(33(1-t^2)^2|F(t)|\), which is at most \(132(1-t)^2|F(t)|\).

For the last assertion consider \(z\to1\). Every \(z\in\DD\) has the stated representation with \(-1<s,t<1\). Indeed \(t/(1+t^2)=\re z/(1+|z|^2)\) uniquely determines \(t\), and then \((z-t)/(1-tz)\) is purely imaginary. As \(z\to1\), we have \(t\to1\), so the bound tends to zero when \(d_1=0\), uniformly in \(s\). Apply this argument to \(-F(-z)\) for the other endpoint.
\end{proof}

\section{A nonreal direction of maximal growth}\label{sec:nonreal}

Suppose \(S_*>0\) and \(d_1=d_{-1}=0\). By Lemma~\ref{lem:tangent}, a sequence realizing \(S_*\) can only accumulate at nonreal points of the circle. The difficulty is that its angle may change with the radius. Even a convergent sequence of angles need not approach its limit on the scale \(1-r\).

We will compare the growth at two nearby radii on a single ray. To do so we need a scalar projection that is univalent on a large hyperbolic disk. Example~\ref{ex:fold} explains why an arbitrary projection will not do. We choose it at a point of large modulus and prove that it works on the whole disk.

\subsection{Local control of the sphere radius}

For a univalent planar function omitting zero, the quarter theorem bounds the logarithmic derivative in terms of the distance to the boundary. The following estimate serves a similar purpose for the radius \(|\im F|\) of a moving image sphere.

\begin{lemma}\label{lem:radius}
There is an absolute constant \(C\) such that
\begin{equation}\label{eq:radius}
    \dist(z,\partial\DD_+)\,|F'(z)|\le C|\im F(z)|
                      \qquad(z\in\DD_+,\ f\in\sh).
\end{equation}
\end{lemma}

\begin{proof}
A violation of the estimate would give a nonconstant entire map that inherits the restriction on the number of preimages. We first construct this map, then use the restriction twice.

\proofstep{Rescaling at a point of large derivative} If the estimate fails, we can choose stems and points of \(\DD_+\) at which \(\dist(z,\partial\DD_+)|F'(z)|/|\im F(z)|\) tends to infinity. At each such point take the largest open disk centered there and contained in \(\DD_+\). Map the unit disk affinely onto each of these disks. The resulting maps \(F_j\) satisfy \(k_j(0)\to\infty\), where \(k_j=|F_j'|/|\im F_j|\). The denominator is positive by injectivity. Let \(z_j\) maximize \((1/2-|z|)k_j(z)\) on \(|z|\le1/2\). Write \(L_j\) for the maximum and \(\ell_j=k_j(z_j)\). Then \(L_j\to\infty\). For \(|u|<L_j/2\) put
\[
        W_j(u)=\frac{F_j(z_j+u/\ell_j)-\re F_j(z_j)}
                                {|\im F_j(z_j)|}.
\]
In this disk \(1/2-|z_j+u/\ell_j|\ge(1/2-|z_j|)/2\). Maximality gives \(|W_j'|\le2|\im W_j|\), with \(|W_j'(0)|=|\im W_j(0)|=1\). Integrating along radii, first for \(\log|\im W_j|\) and then for \(W_j\), gives
\[
    \mathrm e^{-2|u|}\le|\im W_j(u)|\le |W_j(u)|
                                  \le\mathrm e^{2|u|}.
\]
A subsequence converges locally uniformly to an entire map \(W\) with \(|W'(0)|=1\).

\proofstep{A polynomial growth bound} Fix a real orthonormal basis \(e_1,\ldots,e_4\) and take \(T\) large. For \(T\le t\le2T\) the functions \(N(W_j-t e_k)\) have no zeros on the closed unit disk for large \(j\), by the preceding estimate and \eqref{eq:sphere}. Each has at most one zero on its entire disk of definition. Indeed, all original parameters lie in \(\DD_+\), and only real translations and positive dilations have been applied to the target. In Jensen's formula a single zero outside the unit circle contributes at most \(\log R\). Thus, for \(1<R<L_j/2\),
\[
  \int_0^{2\pi}\log|N(W_j(R\mathrm e^{\ii\theta})-t e_k)|
                         \frac{\dd\theta}{2\pi}\le C_T+\log R .
\]
Write \(\log^+x=\log\max\{1,x\}\). For any complex \(\lambda\),
\[
       \frac1T\int_T^{2T}\log|t-\lambda|\,\dd t
                \ge\log^+|\lambda|-C_T .
\]
This follows from local integrability of the logarithm, with a uniform bound for its negative part, and from \(|t-\lambda|\ge|\lambda|/2\) for \(|\lambda|>4T\). The two roots in \(t\) of \(N(X-t e_k)\) sum to \(2X\cdot e_k\). Choose a coordinate with \(|X\cdot e_k|\ge |X|/2\). At least one of the two roots has modulus at least \(|X|/2\). Factoring all four quadratics, averaging over \(t\) and summing the Jensen estimates therefore gives
\[
       \int_0^{2\pi}\log^+|W_j(R\mathrm e^{\ii\theta})|
                            \frac{\dd\theta}{2\pi}\le C+4\log R .
\]
The Poisson kernel is at most three on the concentric disk of half the radius. Subharmonicity of \(\log^+|W_j|\) gives \(\log^+|W_j|\le C'+12\log R\) there. Pass to the limit for fixed \(R\), then let \(R\to\infty\). Cauchy's inequalities imply that \(W\) is a polynomial.

\proofstep{Reflection across the real axis} Fix \(v\in\CC\). The polynomial \(N(W(u)-\overline{W(v)})\) has no zeros. To see this, consider first the approximating functions \(N(W_j(u)-\overline{W_j(v)})\). The original parameters for the first term are in the upper half-disk, while conjugating the second term reflects its parameter into the lower half-disk. Lemma~\ref{lem:realroots} excludes a zero. At \(u=v\) the limit is \(-4|\im W(v)|^2\ne0\), so Hurwitz's theorem applies. A zero-free polynomial is constant. Subtracting the identities for \(v_1\) and \(v_2\) shows that \(W(u)\cdot\overline{W(v_1)-W(v_2)}\) is constant in \(u\). Evaluation at \(v_1,v_2\) gives \(|W(v_1)-W(v_2)|^2=0\), contrary to \(|W'(0)|=1\).
\end{proof}

\subsection{Choosing a projection on a large disk}

For a null vector \(L\) with \(|L|=\sqrt2\) write \(g_L=L\cdot F\). We first bound the size of a value at which this projection fails to be one-to-one. Suppose \(g_L(z)=g_L(w)=\lambda\ne0\) with \(z\ne w\). We can realize both parameters as roots over the same complex target \(P=L^c/(2\lambda)\) for the exterior stem \(F^{-1}\). Indeed, quaternionic conjugation preserves the bilinear dot product, so
\[
       N\left(F^{-1}-P\right)
           =\frac{1-g_L/\lambda}{N(F)},\qquad
       |\im P|=\frac1{2|\lambda|}.
\]
Theorem~\ref{thm:pair} shows that every such repeated value satisfies
\begin{equation}\label{eq:repeat}
       |\lambda|\le\frac{1}{2\cB(z,w)}
                        \qquad\text{when }\cB(z,w)>0 .
\end{equation}
The right-hand side is independent of \(L\). We can therefore use many projections to locate \(F(z)\) and \(F(w)\) relative to a complex line before choosing one projection for the disk.

The linear algebra we need is the following estimate for \(D\ne0\) in \(\CC^4\),
\begin{equation}\label{eq:span}
       \dist(X,\CC D)\le C
         \max_{\substack{N(L)=0,\ |L|=\sqrt2\\ L\cdot D=0}}|L\cdot X|.
\end{equation}
As in \eqref{eq:dual}, reduce \(D\) to \(a e_1+\ii b e_2\) with \(a\ge b\ge0\). Its bilinear orthogonal complement has Hermitian orthonormal basis
\[
            E=\frac{-\ii b e_1+a e_2}{\sqrt{a^2+b^2}},\quad
            e_3,\quad e_4 .
\]
The vectors \(e_3\pm\ii e_4\) and \(E\pm\ii\sqrt{N(E)}\,e_3\) are null and have lengths between one and \(\sqrt2\). Their pairings control \(e_3\cdot X,e_4\cdot X\) and \(E\cdot X\), including the case \(N(E)=0\). The sum of the squared moduli of these three coordinates is the squared distance on the left, since the conjugate basis spans the Hermitian orthogonal complement of \(D\).

To compare values on a fixed ray, put, for \(0<h<1\) and \(|\xi|=1\),
\[
                  D_f(h,\xi)=h^2\bstar{F((1-h)\xi)}.
\]
On a real radius the monotonicity from Section~\ref{sec:distortion} gives a direct comparison. Away from the real axis we will allow a factor \(1+Ch^c\). The important point is that the errors form a summable geometric progression when the distance from the boundary is doubled.

\begin{lemma}\label{lem:almost}
Let \(\Gamma\) be a compact arc of the open upper semicircle and let \(\tau>0\). There are an absolute constant \(c>0\) and constants \(C,h_0>0\), depending only on \(\Gamma\) and \(\tau\), such that for every \(f\in\sh\), \(\xi\in\Gamma\) and \(0<h<h_0\),
\[
   D_f(h,\xi)\ge\tau\quad\Longrightarrow\quad
   D_f(h,\xi)\le(1+Ch^c)D_f(kh,\xi)\qquad(1\le k\le2).
\]
\end{lemma}

\begin{proof}
We will choose a disk large enough for the planar quarter theorem to give the desired factor \(k^2\) up to a small error. At the same time, we must keep all the projected values on this disk above the repetition threshold in \eqref{eq:repeat}.

\proofstep{Size of the disk} Let \(z_0=(1-h)\xi\). Give \(\DD\) the hyperbolic length element \(2|\dd z|/(1-|z|^2)\) and let \(\mathcal D_h\) be the hyperbolic disk of radius \(c\log(1/h)\) about \(z_0\). We will choose \(0<c<1/2\) below. For \(z\in\mathcal D_h\),
\[
                1-|z|\ge h^{1+c},\qquad |z-\xi|\le C h^{1-c}.
\]
Along a unit speed hyperbolic geodesic from \(z_0\), the absolute derivative of \(\log(1-|z|)\) is at most one and the Euclidean speed is at most \(1-|z|\). Integration gives both bounds. For small \(h\) the disk stays a fixed distance from the real axis. In particular the sine in \(\cB(z,w)\) is bounded away from zero for \(z,w\in\mathcal D_h\), so
\[
                       \cB(z,w)\ge c_{\Gamma} h^{1+c}.
\]

\proofstep{A lower bound throughout the disk} At \(z_0\) the farthest point of the image sphere has modulus at least \(\tau h^{-2}\). The nearest has modulus \(O_{\Gamma}(h^{-1})\) by \eqref{eq:two-bounds}. Their difference in modulus cannot exceed the diameter, so \(|\im F(z_0)|\ge(\tau/4)h^{-2}\) for small \(h\). Throughout \(\mathcal D_h\) the distance to \(\partial\DD_+\) equals \(1-|z|\). By Lemma~\ref{lem:radius} the derivative of \(\log|\im F|\) along the same unit speed geodesics is bounded by an absolute constant \(C_0\). Integrating \eqref{eq:radius} gives
\begin{equation}\label{eq:large}
  \bstar{F(z)}\ge|\im F(z)|\ge
                 (\tau/4)h^{-2+C_0c}\qquad(z\in\mathcal D_h).
\end{equation}
Choose \(c\) so small that \(C_0c+c<1\). Then \(h^{-1-c}=o(h^{-2+C_0c})\). The choice of \(c\) is absolute.

\proofstep{One projection for all points} Fix \(z\ne z_0\) in \(\mathcal D_h\) and put \(X=F(z_0)\), \(Y=F(z)\). Each null projection annihilating \(X-Y\) takes the same value at \(z_0\) and \(z\). If the value is nonzero, \eqref{eq:repeat} bounds its modulus by \(C_{\Gamma}h^{-1-c}\). The same bound holds trivially at zero. Applying \eqref{eq:span} to \(D=X-Y\ne0\) we obtain
\[
       \dist(X,\CC(X-Y))=\dist(Y,\CC(X-Y))
                                  \le C_{\Gamma} h^{-1-c}.
\]
By \eqref{eq:large} this distance is \(o(|X|)\) and \(o(|Y|)\), uniformly in \(z\). The unit vectors in the directions of \(X\) and \(Y\) therefore differ by \(o(1)\) after multiplication by a complex phase. Choose \(L_0\) attaining \eqref{eq:dual} at \(X\). Since \(|L_0|=\sqrt2\) and both norms are invariant under a change of phase, the same \(L_0\) satisfies
\[
                 |g_{L_0}(z)|\ge\tfrac12\bstar{F(z)}
                                  \qquad(z\in\mathcal D_h)
\]
for small \(h\). The right-hand side exceeds the bound for a repeated value in \eqref{eq:repeat}. Hence \(g_{L_0}\) is univalent and zero-free throughout \(\mathcal D_h\).

\proofstep{The planar estimate} We can now use the planar Koebe quarter theorem. For a zero-free univalent function \(g\) on the unit disk it gives \((1-|v|^2)|g'(v)|/4\le |g(v)|\), by moving the base point to \(v\). In the hyperbolic metric of any disk this becomes \(|\dd\log |g||\le2\,\dd s_{\rm hyp}\). In unit disk coordinates sending \(z_0\) to \(0\), the radius of \(\mathcal D_h\) and the modulus of the coordinate of \(z_1=(1-kh)\xi\) are, respectively,
\[
               R_h=\frac{1-h^c}{1+h^c},\qquad
               s=\frac{k-1}{k+1-kh}.
\]
Integrating along the radius and using the extremal choice of \(L_0\) at \(z_0\), we obtain
\[
 \frac{\bstar{F(z_0)}}{\bstar{F(z_1)}}
   \le\frac{|g_{L_0}(z_0)|}{|g_{L_0}(z_1)|}
   \le\left(\frac{R_h+s}{R_h-s}\right)^2
   \le k^2(1+Ch^c).
\]
The last inequality is uniform for \(1\le k\le2\), since \(s\) stays away from one and \((1+s)/(1-s)=k+O(h)\). The factor \(k^2\) cancels in the ratio \(D_f(h,\xi)/D_f(kh,\xi)\), as required.
\end{proof}

\subsection{Fixing the point on the unit circle}

To keep the angle fixed we first move inward along each maximizing ray to a radius independent of the sequence. Only then do we pass to the limit in the angles.

\begin{proposition}\label{prop:nonreal}
If \(S_*>0\) and \(d_1=d_{-1}=0\), there is a point \(\xi\) on the open upper semicircle with
\[
                     \lim_{h\downarrow0}D_f(h,\xi)=S_* .
\]
For every sequence \(\delta_j\downarrow0\) we may pass to a subsequence such that, locally uniformly on \(\Pi\),
\[
   \delta_j^2 F\big(\xi(1-\delta_j\zeta)\big)\longrightarrow A/\zeta^2,
           \qquad N(A)=0,\qquad\bstar{A}=S_* .
\]
\end{proposition}

\begin{proof}
By conjugate symmetry we may choose \(h_j\downarrow0\) and \(\xi_j\to\xi\) on the closed upper semicircle with \(D_f(h_j,\xi_j)\to S_*\). Lemma~\ref{lem:tangent} excludes the endpoints. Choose a compact arc \(\Gamma\) of the open upper semicircle containing \(\xi\) and all sufficiently late \(\xi_j\) in its interior.

\proofstep{From moving rays to one ray} Apply Lemma~\ref{lem:almost} with \(\tau=S_*/2\). Fix a small \(H>0\). Starting at \(h_j<H\), double the distance from the circle until a final multiplication by a number in \([1,2]\) gives \(H\). The product of the error factors is at most \(\exp(C_1 H^c)\), since the \(c\)-th powers of the successive distances sum to at most a constant times \(H^c\). Choose \(H\) small enough and then \(j\) large enough that \(D_f(h_j,\xi_j)\exp(-C_1 H^c)>\tau\). This keeps the hypothesis of the lemma valid at each step. Continuity at the fixed radius \(1-H\) now gives
\[
                      D_f(H,\xi)\ge S_*\exp(-C_1 H^c).
\]
The reverse limsup bound follows from the definition of \(S_*\).

\proofstep{The limiting complex line} Take a locally uniform limit \(G\) of the rescaled stems, using the first estimate in \eqref{eq:two-bounds}. The fixed-ray limit just proved gives \(\bstar{G(x)}=S_*/x^2\) for real \(x>0\). In the second estimate of \eqref{eq:two-bounds}, the unscaled right-hand side grows only as \(O(\delta_j^{-1})\) on compact subsets of \(\Pi\). Thus \(\sigma_-(G(\zeta))=0\) for \(\zeta\in\Pi\). By \eqref{eq:sv}, \(A=G(1)\) is nonzero and null.

For \(h=\delta_j\), the points \(\xi(1-h\zeta)\) with \(\zeta\) in a fixed compact subset of \(\Pi\) lie in \(\mathcal D_h\) for all large \(j\). Indeed their hyperbolic distances from \((1-h)\xi\) stay bounded, as is seen by mapping the latter point to \(0\). The approximation by a complex line in the proof of Lemma~\ref{lem:almost} therefore gives \(G(\zeta)\in\CC A\). Pass to a further subsequence so that the maximizing vectors \(L_0\) converge to \(L\). We have \(|L\cdot A|=\bstar{A}\).

\proofstep{Identification of the scalar factor} Since \(G\) takes values in \(\CC A\), we need only determine the scalar function
\[
                      g(\zeta)=\frac{L\cdot G(\zeta)}{L\cdot A}.
\]
On each relatively compact subdomain of \(\Pi\) the approximating projections are eventually univalent and zero-free. The limit is nonconstant since \(|g(x)|=x^{-2}\) on the positive axis. Hurwitz's theorem gives univalence and absence of zeros on \(\Pi\).

The hyperbolic density on \(\Pi\) is \(1/\re\zeta\). The planar estimate in the proof of Lemma~\ref{lem:almost} gives \(|g'(x)/g(x)|\le2/x\). Differentiating \(\log|g(x)|=-2\log x\) already accounts for the full bound, since the real part of \(g'(x)/g(x)\) equals \(-2/x\). Its imaginary part must vanish. This is the scalar version of the equality argument in Lemma~\ref{lem:real}. The identity theorem and \(g(1)=1\) give \(g(\zeta)=\zeta^{-2}\), hence \(G(\zeta)=A/\zeta^2\).
\end{proof}

\section{From the local limits to the coefficients}\label{sec:coefficients}

The limits in Sections~\ref{sec:real} and~\ref{sec:nonreal} describe \(F\) on arcs of length comparable to \(1-r\). A Taylor coefficient, however, involves an integral over the whole circle. Even a good approximation on the distinguished arcs leaves open the size of the integral over their complement.

We compute a nonnegative circular integral in two ways. Integrating Jensen's formula along a real line gives its total mass in terms of a root count. The limiting functions give the mass near the points of maximal growth. The two answers agree. This will give the \(L^1\) approximation needed for Cauchy's formula.

\subsection{An integrated form of Jensen's formula}

There are two variables in the root count. We first fix a value \(X\in\CC^4\) and solve the target equation along a complexified line. For a unit vector \(\omega\in\RR^4\), define
\[
 \cJ_{\omega}(X)=|\im\lambda_1|+|\im\lambda_2|,\qquad
 N(X-\lambda \omega)=(\lambda-\lambda_1)(\lambda-\lambda_2).
\]
For example, if \(X=g\omega\) with \(g\in\CC\), the quadratic is \((\lambda-g)^2\) and \(\cJ_{\omega}(X)=2|\im g|\). A single line need not detect every direction of a vector-valued map. Four orthogonal lines suffice.

The function \(\cJ_{\omega}\) is continuous, nonnegative and homogeneous of degree one under positive real dilations. For any real orthonormal basis \(e_1,\ldots,e_4\) there are constants \(c,C>0\) such that
\begin{equation}\label{eq:coercive}
        c\bstar{X}\le\sum_{k=1}^4\cJ_{e_k}(X)\le C\bstar{X}.
\end{equation}
Indeed, if all the roots are real, their sums show that \(X\) is real. For real \(X\) the discriminant in direction \(e_k\) is \(-4|X\wedge e_k|^2\). Its nonnegativity forces \(X\) to be parallel to every basis vector. Thus the sum vanishes only at zero, and compactness proves \eqref{eq:coercive}.

Now fix the target \(t\omega\) with \(t\in\RR\setminus\{0\}\) and count zeros in the source variable. For a holomorphic map \(G:\DD\to\CC^4\) with \(G(0)=0\), let \(n_{G,\omega}(s,t)\) denote the number of zeros of \(N(G(z)-t\omega)\) in \(|z|<s\), counted with multiplicity. Recall that \(\dd m=\dd\theta/(2\pi)\).

\begin{lemma}\label{lem:jensen}
For \(0<r<1\),
\begin{equation}\label{eq:jensen}
      \pi\int_0^{2\pi}\cJ_{\omega}(G(r\mathrm e^{\ii\theta}))\,\dd m
         =\int_0^r\int_\RR n_{G,\omega}(s,t)\,\dd t\,\frac{\dd s}{s}.
\end{equation}
\end{lemma}

\begin{proof}
Apply Jensen's formula to \(N(G-t\omega)\), whose value at zero is \(t^2\), and integrate in \(t\) over \([-T,T]\). For fixed \(z\) on the circle, factor the quadratic in \(t\). Each factor contributes a one-dimensional logarithmic integral,
\[
 \lim_{T\to\infty}\int_{-T}^T
          \big(\log|t-\lambda|-\log|t|\big)\,\dd t
                     =\pi|\im\lambda|.
\]
For real \(\lambda\) this follows by translation. For \(\lambda=a+\ii b\), subtract the identity for \(a\). The difference is the integral of \(y/((t-a)^2+y^2)\) over \(t\in\RR\) and \(0<y<|b|\). The integral in \(t\) is \(\pi\).

As \(z\) runs around a fixed circle, both roots stay in a compact set. Their logarithmic singularities are uniformly integrable on bounded \(t\)-intervals, and pairing the tails at \(t\) and \(-t\) leaves \(O(|\lambda|^2/t^2)\). This justifies the interchange of integrals and passage to the limit on the circle.

On the counting side use monotone convergence. For fixed \(t\ne0\), \(n_{G,\omega}(s,t)\) is the left derivative with respect to \(\log s\) of the circular mean of \(\log|N(G-t\omega)|\). That mean is continuous in \((s,t)\) for \(0<s<1\), \(t\ne0\). In particular the count is measurable.
\end{proof}

\proofstep{The case of zero growth index} If \(S_*=0\), the integrated formula already settles the coefficient limit. For \(G=F\), Lemma~\ref{lem:realroots} gives \(n_{F,\omega}(s,t)\le2\). The count vanishes for \(|t|>M_f(s)\) by \eqref{eq:sphere} and the maximum principle. Sum \eqref{eq:jensen} over the four basis directions and use \eqref{eq:coercive} to obtain
\[
    \int_0^{2\pi}\bstar{F(r\mathrm e^{\ii\theta})}\,\dd m
       \le C\int_0^r M_f(s)\,\frac{\dd s}{s}
                         =o\big((1-r)^{-1}\big).
\]
Here \(M_f(s)=O(s)\) near \(0\), and \(M_f(s)=o((1-s)^{-2})\) near \(1\). Cauchy's formula on \(r=1-1/n\) now gives \(|a_n|=o(n)\), which proves Theorem~\ref{thm:hayman} in this case.

\subsection{A linear bound for the whole class}

For a single Taylor coefficient we can choose the line after fixing the order \(n\). This avoids the comparison constant in \eqref{eq:coercive}. Since the two roots defining \(\cJ_{\omega}(X)\) satisfy \(\lambda_1+\lambda_2=2X\cdot\omega\), we have
\[
            \cJ_{\omega}(X)\ge2|\im(X\cdot \omega)| .
\]
By the growth theorem \(n_{F,\omega}(s,t)\) vanishes for \(|t|>s(1-s)^{-2}\), and otherwise it is at most two. Formula \eqref{eq:jensen} gives
\[
  2\pi\int_0^{2\pi}|\im(F(r\mathrm e^{\ii\theta})\cdot \omega)|\,\dd m
     \le\int_0^r\frac{4\,\dd s}{(1-s)^2}=\frac{4r}{1-r} .
\]
The scalar function \(F\cdot \omega=\sum z^n(a_n\cdot \omega)\) has real coefficients, so the sine coefficients of its imaginary part are \(r^n(a_n\cdot \omega)\). Hence
\[
  r^n|a_n\cdot \omega|\le
   2\int_0^{2\pi}|\im(F(r\mathrm e^{\ii\theta})\cdot \omega)|\,\dd m
     \le\frac4\pi\,\frac r{1-r} .
\]
For \(a_n\ne0\) choose \(\omega=a_n/|a_n|\), and put \(r=1-1/n\), \(n\ge2\). We obtain
\[
   |a_n|\le\frac{4n}\pi\Big(1+\frac1{n-1}\Big)^{n-1}
       <\frac{4\mathrm e}\pi\,n ,
\]
as asserted in Theorem~\ref{thm:uniform}\textup{(i)}.

\subsection{How the two roots are distributed}

We return to Theorem~\ref{thm:hayman} and assume \(S_*>0\). Choose the boundary point \(\xi\) before choosing a sequence of radii. If \(d_1\) or \(d_{-1}\) is positive, take the corresponding endpoint and set \(d=d_\xi\). Otherwise use Proposition~\ref{prop:nonreal} and put \(d=S_*\). By Lemma~\ref{lem:real} and Proposition~\ref{prop:nonreal}, every sequence \(\delta_j\downarrow0\) has a subsequence along which
\begin{equation}\label{eq:profile}
       \delta_j^2 F\big(\xi(1-\delta_j\zeta)\big)\to A/\zeta^2
                   \quad(\zeta\in\Pi),\qquad \bstar{A}=d>0,
\end{equation}
locally uniformly. At a real endpoint \(A\) is real. At a nonreal point \(A\) is null, and the limit at \(\bar\xi\) has numerator \(\bar A\). At this stage we still have to show that a positive real index equals \(S_*\).

To compute the coefficients suggested by this limit, recall the planar Koebe function \(K(v)=v/(1-v)^2\) and put
\begin{equation}\label{eq:model}
 H(z)=
 \begin{cases}
        A K(z/\xi),&\xi\in\RR,\\
        A K(z/\xi)+\bar A K(z/\bar\xi),&\xi\notin\RR.
 \end{cases}
\end{equation}
Both expressions are of real type. For a nonreal point the second summand supplies the reflected limit. We will pass from the local convergence in \eqref{eq:profile} to the following estimate on the entire circle of radius \(r_j=1-\delta_j\),
\begin{equation}\label{eq:mean}
       \delta_j\int_0^{2\pi}
          \bstar{(F-H)(r_j\mathrm e^{\ii\theta})}\,\dd m\to0.
\end{equation}

\proofstep{Roots in the half-plane} Choose a real orthonormal basis. If \(A\) is real, require that no basis vector be parallel to \(A\). Otherwise require that each have nonzero dot product with \(\im A\). A generic rotation suffices. Fix one such basis vector \(\omega\) and let \(\lambda_1,\lambda_2\) be the roots of \(N(A-\lambda\omega)\), numbered so that \(\lambda_1\notin\RR\).

For \(v\in\RR\setminus\{0\}\), the equation \(N(A/\zeta^2-v\omega)=0\) on \(\Pi\) means that \(\zeta^2=\lambda_i/v\) for one of these roots. If \(A\) is real they are nonreal conjugates of equal modulus. Each gives one simple root in \(\Pi\), and the two roots there are conjugate.

If \(A\) is null, then \(\lambda_1=2A\cdot\omega\notin\RR\) and \(\lambda_2=0\). Only \(\lambda_1\) gives a root in \(\Pi\). It is simple, and the limit at \(\bar\xi\) supplies its conjugate. In both cases the common real part of the two half-plane roots is
\[
        \gamma(v)=\re\sqrt{\lambda_1/v}>0 .
\]

\proofstep{Roots in the disk} By \eqref{eq:profile} and Rouch\'e's theorem, the target \(\delta_j^{-2}v\omega\) has roots for \(F\) tending to these two roots in the rescaled coordinates. They exhaust the count allowed by injectivity. Since \(|1-\delta_j\zeta|=1-\delta_j\re\zeta+O(\delta_j^2)\) on bounded sets, the test for membership in \(|z|<1-u\delta_j\) is asymptotically \(\re\zeta>u\). For fixed \(u>0\), \(u\ne\gamma(v)\), we obtain
\begin{equation}\label{eq:count}
           n_{F,\omega}(1-u\delta_j,v/\delta_j^2)
                 \longrightarrow 2\,\mathbf1_{\{u<\gamma(v)\}} .
\end{equation}
Figure~\ref{fig:scaling} shows how the same count arises from one real endpoint or from a conjugate pair.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[diagram]
  \foreach \a in {0,4.80}{
   \begin{scope}[shift={(\a,0)}]
    \fill[sea!8] (0,0) circle (1.40);
    \draw[slate,line width=.6pt] (0,0) circle (1.75);
    \draw[sea,thin,dashed] (0,0) circle (1.4);
    \draw[slate,thin] (-1.86,0)--(1.9,0);
    \node[below left=-1pt] at (0,0) {\(0\)};
   \end{scope}
  }
  \draw[sea,line width=1.75pt] (-22:1.75) arc[start angle=-22,end angle=22,radius=1.75];
  \fill[sea] (1.75,0) circle (1.6pt) node[right=2pt] {\(1\)};
  \foreach \s in {-1,1}{
    \draw[guide] (1.75,0)--(1.2075,{\s*.28});
    \fill[ember] (1.2075,{\s*.28}) circle (2.15pt);
  }
  \node[dlabel] at (0,-2.18) {One real endpoint};
  \begin{scope}[shift={(4.8,0)}]
    \foreach \s/\lbl in {1/\xi,-1/\bar\xi}{
       \draw[sea,line width=1.75pt] ({\s*57-16}:1.75)
          arc[start angle={\s*57-16},delta angle=32,radius=1.75];
       \draw[guide] ({\s*57}:1.75)--({\s*43.94}:1.2395);
       \fill[sea] ({\s*57}:1.75) circle (1.6pt)
                              node[right=3pt] {\(\lbl\)};
       \fill[ember] ({\s*43.94}:1.2395) circle (2.15pt);
    }
    \node[dlabel] at (0,-2.18) {Two conjugate endpoints};
  \end{scope}
  \begin{scope}[shift={(7.98,0)}]
    \fill[sea!8] (1.30,-1.65) rectangle (3.62,1.65);
    \draw[axis] (0,-1.77)--(0,1.82) node[left] {\(\im\zeta\)};
    \draw[axis] (-.1,0)--(3.90,0) node[right] {\(\re\zeta\)};
    \draw[sea,thin,dashed] (1.30,-1.65)--(1.30,1.65);
    \draw[guide] (2.015,-1.04)--(2.015,1.04);
    \fill[ember] (2.015,1.04) circle (2.15pt);
    \fill[ember] (2.015,-1.04) circle (2.15pt);
    \node[below left=1pt,fill=white,inner sep=1pt] at (1.30,0) {\(u\)};
    \node[above right=2pt,fill=sea!8,inner sep=1pt] at (2.015,0) {\(\gamma(v)\)};
    \node[dlabel] at (1.84,-2.18) {Rescaled coordinates};
  \end{scope}
\end{tikzpicture}
\figcap{The two roots for a large real target. The shaded disks have radius \(1-u\delta\). In the coordinates \(z=\xi(1-\delta\zeta)\) their boundary tends to \(\re\zeta=u\). In the middle picture each root uses the coordinates at its own endpoint. Both roots are counted when \(\gamma(v)>u\).}\label{fig:scaling}
\end{figure}

\subsection{Control of the complementary arcs}

We now compare the mass obtained from the root count with the mass on the arcs where we know the rescaled limit. We do this for a single basis direction \(\omega\) before summing over the basis.

\proofstep{The full circle} Multiply \eqref{eq:jensen} for \(F\) at \(r_j=1-\delta_j\) by \(\delta_j\). With \(s=1-u\delta_j\) and \(t=v/\delta_j^2\) the right-hand side becomes
\[
     \int_1^{1/\delta_j}
       \frac{1}{1-u\delta_j}
         \int_\RR n_{F,\omega}(1-u\delta_j,v/\delta_j^2)\,\dd v\,\dd u .
\]
The count is at most two and vanishes unless \(|v|\le(1-u\delta_j)/u^2\), by the growth theorem. For fixed \(u\) this bounds the range of \(v\) and allows us to use \eqref{eq:count} under the inner integral. After integration in \(v\) the integrand in \(u\) is bounded by \(4/u^2\). Dominated convergence therefore gives the limit
\[
   2\int_\RR(\gamma(v)-1)_+\,\dd v=2|\lambda_1| .
\]
To evaluate it, let \(\lambda_1=|\lambda_1|\mathrm e^{\ii\psi}\) with \(|\psi|<\pi\). For \(v>0\) we have \(\gamma(v)=(|\lambda_1|/v)^{1/2}\cos(\psi/2)\), and this half-line contributes \(|\lambda_1|\cos^2(\psi/2)\) to the integral of \((\gamma-1)_+\). The other half-line contributes \(|\lambda_1|\sin^2(\psi/2)\) in the same way. We have proved
\begin{equation}\label{eq:meanJ}
     \delta_j\int_0^{2\pi}\cJ_{\omega}(F(r_j\mathrm e^{\ii\theta}))\,\dd m
        \longrightarrow\frac2\pi|\lambda_1| .
\end{equation}

\proofstep{The arcs near the poles} Let \(E_{j,L}\) consist of the arcs within angular distance \(L\delta_j\) of \(\xi\) or \(\bar\xi\). Fix \(L\). At \(r_j\xi\mathrm e^{\ii\delta_j y}\) the rescaled coordinate \(\zeta\) tends to \(1-\ii y\). By \eqref{eq:profile} and homogeneity of \(\cJ_{\omega}\), the contribution of the arc at \(\xi\) to the left side of \eqref{eq:meanJ} tends to
\[
   \frac1{2\pi}\int_{-L}^L\cJ_{\omega}\big(A/(1-\ii y)^2\big)\,\dd y
     =\frac1{2\pi}\sum_{i=1}^2\int_{-L}^L
          \left|\im\frac{\lambda_i}{(1-\ii y)^2}\right|\dd y ,
\]
and in the nonreal case the arc at \(\bar\xi\) contributes the same amount. With \(y=\tan\varphi\) we find, for every \(\lambda\in\CC\),
\[
   \int_\RR\left|\im\frac{\lambda}{(1-\ii y)^2}\right|\dd y
      =\int_{-\pi/2}^{\pi/2}
          \big|\im(\lambda\mathrm e^{2\ii\varphi})\big|\,\dd\varphi
      =2|\lambda| .
\]
Let \(L\to\infty\). For a real endpoint both \(\lambda_i\) contribute, and \(|\lambda_2|=|\lambda_1|\). For a nonreal point only \(\lambda_1\) contributes at \(\xi\), but the arc at \(\bar\xi\) gives the same amount. In either case the sum is \(2|\lambda_1|/\pi\), exactly the full limit in \eqref{eq:meanJ}.

\proofstep{The remaining arcs} The integrand in the \(y\)-integral is at most \(|\lambda|/(1+y^2)\). For finite \(L\ge1\), the difference between the limiting mass of the full circle and that of \(E_{j,L}\) is therefore at most \(C/L\). Positivity gives
\[
  \limsup_{j\to\infty}\delta_j
      \int_{E_{j,L}^{\,c}}\cJ_{\omega}(F)\,\dd m\le C/L,\qquad L\ge1 .
\]
Summing over the basis and using \eqref{eq:coercive} gives the same bound for \(\bstar{F}\). For the model \(H\) in \eqref{eq:model} it follows by integrating \(C/(\delta_j^2+\theta^2)\) for \(|\theta|\ge L\delta_j\), with \(\theta\) measured from each pole. On \(E_{j,L}\) itself, \(\delta_j^2(F-H)\to0\) uniformly and the arcs have length \(O(L\delta_j)\). Letting first \(j\to\infty\) and then \(L\to\infty\) proves \eqref{eq:mean}.

\subsection{Recovery of the two limits}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:hayman}]
We use \eqref{eq:mean} twice, with two different Cauchy kernels.

\proofstep{Maximum modulus} First apply \eqref{eq:mean} with \(\delta_j/2\) in place of \(\delta_j\). The numerator \(A\) in \eqref{eq:profile} is unchanged, as is seen by replacing \(\zeta\) by \(\zeta/2\) and dividing the rescaled stem by four. On \(|z|\le1-\delta_j\) the Cauchy kernel for the circle of radius \(1-\delta_j/2\), with respect to normalized angular measure, has modulus at most \(2/\delta_j\). Consequently
\[
          \delta_j^2\max_{|z|\le1-\delta_j}
                           \bstar{(F-H)(z)}\longrightarrow0 .
\]
For the model \(H\) the corresponding normalized maximum tends to \(d\). In the nonreal case the two poles have disjoint fixed neighborhoods, and near each pole the other summand is bounded. Outside those neighborhoods both summands are bounded. Evaluating at \((1-\delta_j)\xi\) gives the matching lower bound. Therefore \(\delta_j^2 M_f(1-\delta_j)\to d\). Every sequence of scales has a subsequence with this same limiting value. This proves existence of the full limit and \(d=S_*\).

\proofstep{Individual coefficients} Let \(n_j\to\infty\) be any sequence of positive integers and set \(\delta_j=1/n_j\). Along a subsequence satisfying \eqref{eq:mean}, Cauchy's coefficient formula gives
\[
             |a_{n_j}-[z^{n_j}]H|=o(n_j),
\]
since \((1-1/n_j)^{-n_j}\) is bounded for \(n_j\ge2\). If \(\xi\) is real, then \(|[z^n]H|=nd\). At a nonreal point the two terms of \eqref{eq:model} have rotating complex factors. To see why their sum has the same modulus, write \(A=A_1+\ii A_2\), \(A_1,A_2\in\RR^4\). The identities \(N(A)=0\) and \(\bstar{A}=d\) give \(A_1\perp A_2\) and \(|A_1|=|A_2|=d/2\). Hence
\[
             |[z^n]H|
              =n|A\xi^{-n}+\bar A\bar\xi^{-n}|
              =2n|\re(A\xi^{-n})|=nd .
\]
Thus every subsequence of \(|a_n|/n\) has a further subsequence converging to \(d\). This proves \eqref{eq:index}. The equality case follows from Corollary~\ref{cor:limsup}, which also gives Corollary~\ref{cor:loss}.
\end{proof}

\subsection{The angle of maximal growth}

The vector \(A\) in \eqref{eq:profile} may depend on the subsequence. Its real and imaginary parts, however, have prescribed lengths and inner product. This determines the asymptotic angle between coefficients of comparable orders.

\begin{corollary}\label{cor:angle}
Suppose \(d=d(f)>0\). There is a unique \(\theta\in[0,\pi]\) such that
\[
   \lim_{r\uparrow1}(1-r)^2\bstar{F(r\mathrm e^{\ii\theta})}=d .
\]
For any \(0<c<C<\infty\),
\[
  \lim_{n\to\infty}\ 
  \max_{cn\le m\le Cn}
    \left|\frac{a_m\cdot a_n}{mn}-d^2\cos((m-n)\theta)\right|=0 .
\]
In particular, the angle in \(\RR^4\) between \(a_{n+1}\) and \(a_n\) tends to \(\theta\).
\end{corollary}

\begin{proof}
The point \(\xi=\mathrm e^{\ii\theta}\) in \eqref{eq:profile} was chosen independently of the sequence of radii. On each closed arc disjoint from \(\{\xi,\bar\xi\}\), the model \(H\) stays bounded up to the circle. By the uniform estimate for \(\delta_j^2(F-H)\) in the proof of Theorem~\ref{thm:hayman}, \((1-r)^2\bstar{F(r\lambda)}\) tends to zero uniformly on that arc along the chosen subsequence. At \(\xi\) the limit is \(d\). Every sequence of radii has a subsequence with these same limits. This proves existence and uniqueness on the closed upper semicircle.

Take any \(n_j\to\infty\) and use \eqref{eq:mean} on a subsequence with \(\delta_j=1/n_j\). Put \(b_m=[z^m]H\). Cauchy's formula gives \(a_m=b_m+o(n_j)\) uniformly for \(cn_j\le m\le Cn_j\) and for \(m=n_j\), since \((1-1/n_j)^{-m}\) is bounded in this range. When \(0<\theta<\pi\), the vectors \(v_1=2\re A/d\) and \(v_2=2\im A/d\) are orthonormal, and
\[
             b_m/m=d\big(v_1\cos(m\theta)+v_2\sin(m\theta)\big).
\]
At a real endpoint we have \(b_m/m=A\cos(m\theta)\). In either case \(b_m\cdot b_n/(mn)=d^2\cos((m-n)\theta)\). The uniform error estimate proves the asserted limit on the chosen subsequence and hence on the full sequence. For \(m=n+1\) divide by \((|a_{n+1}|/(n+1))(|a_n|/n)\to d^2\) to obtain the assertion about consecutive coefficients.
\end{proof}

The two parameters in \eqref{eq:family} allow the growth index and the limiting angle to vary independently.
\begin{example}\label{ex:values}
Every pair \((d(f),\theta)\) with \(0<d(f)\le1\) and \(0<\theta<\pi\) occurs, already among the functions with \(|a_3-a_2^2|=1\). Let \(I,J\in\SSph\), \(0<\alpha<\pi\), and take
\[
   u_1=\cos\alpha+I\sin\alpha,\qquad u_2=\cos\alpha+J\sin\alpha
\]
in \eqref{eq:family}. Put \(\chi=\frac12(1-JI)\). The identities \(J(1-JI)=(1-JI)I\) and \(J(1+JI)=-(1+JI)I\) imply \(u_2\chi=\chi u_1\) and \(u_2(1-\chi)=(1-\chi)u_1^c\). Insert \(1=\chi+(1-\chi)\) between the two powers in each term of \eqref{eq:family}. The first part gives \(n\) identical terms, and the second gives \(1-\chi\) times a geometric sum in \(\CC_I\). Thus
\[
   a_n=n\,\chi u_1^{n-1}+\frac{\sin(n\alpha)}{\sin\alpha}\,(1-\chi) .
\]
It follows that
\[
   d(f)=|\chi|=\sqrt{\frac{1+I\cdot J}2} .
\]
This is \(\cos(\psi/2)\), where \(\psi\) is the angle between \(I\) and \(J\). If \(J\ne-I\), then \(a_n\cdot a_{n+1}/n^2\to d(f)^2\cos\alpha\), and the angle of Corollary~\ref{cor:angle} is \(\theta=\alpha\). For \(J=-I\) the index is zero.
\end{example}

The coefficient limit is the same for one real endpoint and for a pair of conjugate points. The circular means distinguish them. Here we integrate the greatest modulus on each image sphere against angular measure on the parameter circle. In particular, two distinct conjugate parameters are counted separately.

\begin{corollary}\label{cor:mass}
Let \(d=d(f)>0\), with \(\theta\) as in Corollary~\ref{cor:angle}. Set \(E=\{\mathrm e^{\ii\theta},\mathrm e^{-\ii\theta}\}\), counting a real endpoint only once. For \(1\le s<\infty\) and every continuous function \(\psi\) on \(\partial\DD\),
\[
 \lim_{r\uparrow1}(1-r)^{2s-1}\!
   \int_{\partial\DD}\psi(\lambda)\bstar{F(r\lambda)}^s\,\dd m(\lambda)
   =c(s) d^s\sum_{\xi_0\in E}\psi(\xi_0),\qquad
 c(s)=\frac1{2\pi}\int_{\RR}\frac{\dd t}{(1+t^2)^s}.
\]
If \(d=0\), the limit is zero.
\end{corollary}

\begin{proof}
Put \(\delta=1-r\). When \(d=0\), the mean estimate after Lemma~\ref{lem:jensen}, together with \(\delta^2\bstar{F}\le1\) on \(|z|=r\), gives the result. For \(d>0\) take a subsequence satisfying \eqref{eq:mean}. Both \(\delta^2\bstar{F}\) and \(\delta^2\bstar{H}\) are bounded by two. Since \(x\mapsto x^s\) is Lipschitz on \([0,2]\), replacing \(F\) by \(H\) changes the scaled integral by \(o(1)\).

Near each \(\xi_0\in E\) write \(\lambda=\xi_0\,\mathrm e^{\ii\delta t}\). On a fixed small arc about \(\xi_0\), the summand of \(H\) with pole at \(\xi_0\) satisfies
\[
       \delta^2 d\, |K(r\mathrm e^{\ii\delta t})|
       =\frac{d r\delta^2}{\delta^2+4r\sin^2(\delta t/2)}
       \longrightarrow \frac{d}{1+t^2}.
\]
The left side is bounded by \(C/(1+t^2)\) on the rescaled arc. Any other summand is bounded before rescaling and contributes \(o(1)\) to the scaled integral by the same Lipschitz estimate. Since \(\dd m=\delta\,\dd t/(2\pi)\), dominated convergence gives \(c(s) d^s\psi(\xi_0)\) from this arc. Away from these arcs \(H\) is bounded. The resulting limit is independent of the subsequence.
\end{proof}

Take \(s=1\) and \(\psi\equiv1\). Since \(c(1)=1/2\), the normalized mean \((1-r)\int_{\partial\DD}\bstar{F(r\lambda)}\,\dd m(\lambda)\) tends to \(d/2\) for a real endpoint and to \(d\) for a conjugate pair. In the coefficient calculation the two conjugate contributions combine through the orthogonal vectors \(\re A\) and \(\im A\). This is why both configurations give \(|a_n|/n\to d\).

\section*{Declarations}

\textbf{Data and code availability.} The proofs require no external datasets. The Lean 4 source code and instructions for reproducing the formal verification are available at \url{https://github.com/renhu9120/quaternionic-growth/tree/v1.0.0}.

\textbf{Use of generative AI.} The authors used OpenAI tools, including Codex, to assist with literature searches, mathematical exploration, checking of proofs and Lean formalization. The authors take full responsibility for the mathematical arguments, the formalization, and the final text.

\end{document}